\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage{amsmath,amssymb,mathtools,mathrsfs,microtype,needspace}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks,	linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\hypersetup{pdftitle={Schubert Cox Rings and Root Operators},pdfauthor={JiaRui Fei}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newcommand{\op}[1]{\operatorname{#1}}
\newcommand{\mb}[1]{\mathbb{#1}}
\newcommand{\mc}[1]{\mathcal{#1}}
\newcommand{\mf}[1]{\mathfrak{#1}}

\newcommand{\bs}[1]{\boldsymbol{#1}}

\newcommand{\innerprod}[1]{\langle#1\rangle}
\newcommand{\br}[1]{\overline{#1}}

\newcommand{\wtd}[1]{\widetilde{#1}}
\newcommand{\sm}[1]{\left(\begin{smallmatrix}#1\end{smallmatrix}\right)}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mb{C}}
\newcommand{\Z}{\mb{Z}}
\newcommand{\Q}{\mb{Q}}
\newcommand{\R}{\mb{R}}
\newcommand{\N}{\mb{N}}
\newcommand{\OO}{\mc{O}}
\newcommand{\Up}{\mc{U}_{\mathrm{pol}}}
\newcommand{\Ui}{\mc{U}_{\mathrm{inv}}}
\newcommand{\Lp}{\mc{L}_{\mathrm{pol}}}
\newcommand{\Li}{\mc{L}_{\mathrm{inv}}}
\newcommand{\cL}{\mc{L}}
\newcommand{\cA}{\mc{A}}
\newcommand{\cB}{\mc{B}}
\DeclareMathOperator{\Cox}{Cox}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divisor}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\SL}{SL}

\begin{document}
\raggedbottom

\title{Schubert Cox Rings and Root Operators}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}

\date{}
\dedicatory{}

\begin{abstract}
We realize the Cox ring of every Schubert variety in a symmetrizable Kac--Moody partial flag variety as an upper cluster algebra with polynomial frozen variables and the full divisor class grading. The construction descends from Bott--Samelson varieties for arbitrary words. For each nonzero simple-root operator on the Schubert variety we find a seed in which it differentiates one frozen variable and multiplies by a monomial, up to a scalar. One theta basis respects all the resulting kernel filtrations. We compute its cone in word coordinates and construct toric degenerations of common kernels and joint Rees algebras. For standard Levi actions of finite type that lift to the graded Cox ring, we give tropical formulas for crystal arrows and lattice point formulas for branching multiplicities.
\end{abstract}
\maketitle
%\vspace*{-1.25\baselineskip}
\setcounter{tocdepth}{1}
\tableofcontents
% !TeX spellcheck = en_GB
%\clearpage

\section*{Introduction}

Let $Y$ be a Schubert variety in a partial flag variety of a
symmetrizable Kac--Moody group over $\C$. We study two questions
about sections on $Y$. Which polynomials on the open cell extend
to sections of a given divisorial sheaf? How many times can we
apply a simple-root operator to such a section before it vanishes?
We construct a basis of the Cox ring of $Y$ that reduces both
questions to inequalities on the same set of lattice points.

The open cell is an affine space. The prime divisors
$D_1,\ldots,D_d$ in its complement freely generate the divisor
class group $\Cl(Y)$. For $\lambda=\sum_a m_a[D_a]$, write
$\OO_Y(\lambda)$ for the divisorial sheaf associated to
$\sum_a m_aD_a$. A nonzero polynomial $f$ on the cell represents
a global section of $\OO_Y(\lambda)$ if and only if
\[ \ord_{D_a}(f)+m_a\ge0\qquad(1\le a\le d). \]
As $\lambda$ varies, these inequalities describe the homogeneous
components of the \emph{Cox ring} $\Cox(Y)$, including those of
non-Cartier degree.
For example, the Schubert variety indexed by $3412$ in the complete
flag variety of $\C^4$ has four independent boundary classes and
Picard rank three. In Section~\ref{subsec:singular-schubert} we
compute a four-dimensional space of sections in a non-Cartier
degree and decompose it under a rank-one subgroup.

\medskip
\noindent\textbf{The Cox ring.}
Our first result is an equality of $\Cl(Y)$-graded algebras
\[ \Cox(Y)=\Up(\Sigma_Y), \]
where $\Up$ denotes the upper cluster algebra with polynomial frozen
variables. A reduced expression for the minimal representative of
the Weyl group coset indexing $Y$ determines the seed $\Sigma_Y$.
Its mutation class is independent of that choice
(Theorem~\ref{thm:all-schubert-cox} and
Corollary~\ref{cor:canonical-cox-mutation-class}).

We construct the seed first on the Bott--Samelson variety
$Z_{\mathbf i}$ of a word $\mathbf i=(i_1,\ldots,i_N)$, which need
not be reduced. Let $\tau_k$ be the canonical section of the $k$th
standard boundary divisor. We lift the $k$th prefix minor to a
homogeneous element $x_k$ of the Cox ring by taking the least
possible coefficient at each boundary divisor. If the letter $i_k$
occurs again, write $s(k)$ for its next occurrence. The exchange
relation at $k$ is
\[ x_kx_k'=\tau_{s(k)}M_k^+(x)+\tau_kM_k^-(x), \]
where $M_k^\pm(x)$ are the exchange monomials on the open cell
evaluated at the lifts. The last occurrence of each letter is frozen,
as are all the $\tau_k$.

The same recursion that determines the two boundary coefficients
shows that the frozen degrees sum to the anticanonical class.
This numerical identity has a geometric consequence. By the
criterion in Theorem~\ref{thm:volume-criterion}, the initial
cluster chart and its one-step mutations cover the total coordinate
space in codimension one. Normality then gives the upper cluster
equality for $\Cox(Z_{\mathbf i})$
(Theorem~\ref{thm:arbitrary-word-bott-samelson}).

If $\mathbf i$ is a reduced expression of the minimal coset
representative, the map $Z_{\mathbf i}\to Y$ is birational and
identifies the open cells. We obtain
$\Sigma_Y$ by setting the canonical sections of the exceptional
divisors equal to one. The key to descending the equality of rings
is that the order along each exceptional divisor is independent of
the seed. A single monomial in the exceptional sections therefore
clears the poles in every chart
(Theorem~\ref{thm:cluster-contraction-descent}).

\medskip
\noindent\textbf{Root operators and theta functions.}
Laurent expansions give a numerical test for each of our two questions. Regularity along a frozen divisor imposes a lower
bound on the \emph{least} exponent of its coordinate. A bound on
the length of a root string imposes an upper bound on the
\emph{greatest} exponent of a suitable frozen coordinate. The
second assertion requires a choice of seed that depends on the root.

Let $E_i$ be a nonzero positive simple-root operator on $\Cox(Y)$.
We find an \emph{adapted seed} in which $E_i$ moves just one
coordinate $b$. Write $I$ for the coordinate set and
$\N=\Z_{\ge0}$. The coordinate $b$ is frozen, and
\[ E_i=c x^v\partial_b,\qquad c\in\C^\times,\quad v\in\N^I,\quad v_b=0. \]
Here $x^v$ is the monomial of exponent $v$ and $\partial_b$ denotes
differentiation with respect to $b$. Since $E_i$ kills $x^v$, the
largest $r$ for which $E_i^rf\ne0$ is the degree of $f$ in $b$.
We obtain this seed
by mutating the nonterminal occurrences of $i$ from left to right.
For a nonzero negative simple-root operator $F_i$ whose rank-one
subgroup preserves $Y$, we use a reduced word beginning with $i$
when $i$ is a left descent. Otherwise we reverse the order of the
intervals associated to the word
(Theorem~\ref{thm:uniform-schubert-root-operators}).

Although the seeds vary, the regular theta functions give a
\emph{single} basis compatible with all these kernel filtrations.
In particular, any intersection of kernels of powers of the
operators is spanned by the theta functions it contains. This holds
even when the operators do not commute. The indices of the basis
of $H^0(Y,\OO_Y(\lambda))$ are the lattice points in a bounded
slice of a rational polyhedral cone
(Theorem~\ref{thm:schubert-theta}).

We obtain a theta basis after inverting the frozen variables,
using the maximal green sequences of Shen and Weng
\cite{ShenWeng,GHKK}. To pass to the Cox ring we prove Laurent
finiteness on the chiral dual and apply theta reciprocity and
valuative independence \cite{CMMM}. Theorem~\ref{thm:word-cone}
gives the inequalities in word coordinates. At a terminal minor
the order is the minimum of the suffix sums for its letter.
A single mutation sequence computes the orders at all surviving
boundary sections. We construct it from Qin's interval variables
for the reversed word and the transposed Cartan matrix
\cite{QinIntervals}.

Let a standard Levi subgroup of finite type act on $Y$ by restriction
of the flag variety action, and suppose this action lifts to the
graded Cox ring. The leading terms of the root operators determine
the normal crystal of each section space. In suitable tropical
coordinates each arrow is a translation
(Corollary~\ref{cor:tropical-levi-arrows}). We also obtain adapted
seeds and crystals for projective horospherical varieties with free
class group under a simply connected semisimple group by passing
to the flag variety associated to the open orbit
(Corollary~\ref{cor:horospherical-adapted-operators}).

In Section~\ref{sec:polyhedral-applications} we impose the bounds
for several operators at once. The resulting cones give toric
degenerations of their common kernel and of the Rees algebra of
the joint filtration. For the positive simple-root operators of a
standard Levi subgroup, slicing the common kernel cone by divisor
class and weight gives branching multiplicities. For a class $\lambda$ in the
interior of the effective cone, the relative interior of its slice
has exactly as many lattice points as there are independent
sections of $\OO_Y(\lambda+K_Y)$, where $K_Y$ is a canonical divisor
(Corollary~\ref{cor:adjoint-theta-slices}).

\medskip
\noindent\textbf{Relation to earlier work.}

The cell seeds come from the generalized minors of Berenstein, Fomin,
and Zelevinsky \cite{BFZ}. Gei\ss, Leclerc, and Schr\"oer lifted
cluster structures to multihomogeneous coordinate rings of partial
flags \cite{GLSFlags}. Demonet extended the categorical construction
to non-simply laced types \cite{Demonet}, and Kadhem gave a lifting
construction in arbitrary finite semisimple type \cite{Kadhem}.
Shen and Weng established braid compatibility and maximal green
sequences for positive braid words in symmetrizable Kac--Moody type
\cite{ShenWeng}. Bao and Ye constructed upper cluster structures on
open Richardson varieties, including those in twisted products of
flag varieties
\cite[Theorems~5.13 and~6.5]{BaoYe}.

Mandel interprets upper cluster algebras as Cox rings of cluster
varieties and their partial compactifications
\cite[Theorem~3.6 and Corollary~3.7]{MandelCox}. Starting from a
given compactification, Francone's minimal monomial lifting embeds
an upper cluster algebra in its Cox ring. The two rings agree after
inverting the boundary sections \cite{FranconeLifting},
\cite[Theorem~3.6]{Francone}. For complete flag varieties
Francone proves equality before localization
\cite[Theorem~4.4]{Francone}. We prove this equality for arbitrary
Bott--Samelson varieties and for all Schubert varieties, with the
full Weil class grading. Our proof combines the boundary recursion
with the logarithmic cluster volume form \cite[Appendix~A]{BMRS}.
In finite type, Enwright, Francone, Moraga, and Spink show that
Schubert and Bott--Samelson varieties are of cluster type
\cite[Corollary~1.8]{EFMS}. Here we identify the seed and its
upper cluster algebra explicitly.

In \cite{FeiCrystal} we constructed root derivations using optimized
frozen variables and proved perfectness under a basis hypothesis on
generic characters. Here we start with geometric root operators and
find a reachable seed adapted to each one. We use the
interval mutations of Goodearl and Yakimov \cite{GYIntegral}, the
freezing results of Qin \cite{Qin}, and Tang's results on monomial
derivatives and opposite seeds \cite{Tang}. Tang's comparison uses
the twist of Kimura, Qin, and Wei \cite{KQW}. The perfect-basis
theorem of Berenstein and Kazhdan identifies the resulting Levi
crystals \cite{BK}. For a more general treatment of crystal
structures on theta bases, see \cite{FeiTheta}.
In the horospherical case the underlying
description of the Cox ring as a polynomial extension is due to
Brion and Gagliardi \cite{BrionWonderful,GagliardiCox}.

Several polyhedral constructions describe sections of line bundles
on flag and Bott--Samelson varieties. These include Caldero's toric
degenerations \cite{Caldero}, Fujita's generalized string polytopes
\cite{FujitaBS}, and the global value semigroups of Merz, Schmitz,
and Sepp\"anen \cite{MerzSchmitzSeppanen}. For Schubert varieties,
Fujita and Oya use cluster valuations \cite{FujitaOya}, and Rietsch
and Williams construct superpotential polytopes in the Grassmannian
case \cite{RietschWilliams}. Boundary inequalities for theta functions
also occur in plethysm algebras \cite{FanFeiBosonic}. Our construction
keeps track of the full divisor class together with all the
simple-root filtrations.

\medskip
\noindent\textbf{Conventions.}
Frozen variables are polynomial unless explicitly inverted.
We index the rows of an exchange matrix by the mutable variables
and its columns by all variables. We write $\mathbf1_P$ for the
indicator of a condition $P$. All Schubert and Bott--Samelson
varieties in this paper are finite-dimensional and projective.

\section{A criterion for equality with the upper cluster algebra}\label{sec:criterion}

\subsection{Seeds with polynomial frozen variables}

Let $I$ be a finite set, partitioned into the sets $I_{\mathrm{mut}}$
of \emph{mutable} indices and $I_{\mathrm{fr}}$ of \emph{frozen} indices.
A \emph{seed} $\Sigma=(\mathbf x,B)$ consists of algebraically
independent coordinates $\mathbf x=(x_j)_{j\in I}$ and an integer
matrix $B=(B_{kj})$ with rows indexed by $I_{\mathrm{mut}}$ and
columns by $I$. The \emph{principal part}, the submatrix on $I_{\mathrm{mut}}$,
is skew-symmetrizable. Thus some positive numbers $\delta_k$ satisfy
$\delta_kB_{kl}=-\delta_lB_{lk}$ for mutable $k,l$.
We call $B$ the \emph{extended exchange matrix}, and say that
the seed has \emph{full rank} if $B$ has full row rank.

For $a\in\Z$, write $[a]_+=\max(a,0)$. The \emph{mutation}
$\mu_k\Sigma$ at $k\in I_{\mathrm{mut}}$ replaces $x_k$ by $x_k'$
according to the exchange relation
\begin{equation}\label{eq:exchange-convention}
 x_kx_k'=\prod_{j\in I}x_j^{[B_{kj}]_+}+\prod_{j\in I}x_j^{[-B_{kj}]_+}.
\end{equation}
It replaces $B$ by the matrix $B'$ with $B'_{ij}=-B_{ij}$ if
$i=k$ or $j=k$, and otherwise
\[ B'_{ij}=B_{ij}+[B_{ik}]_+[B_{kj}]_+-[-B_{ik}]_+[-B_{kj}]_+. \]
This is the transpose of the convention in \cite{BFZ}.
We write $\Sigma'\sim\Sigma$ if mutations take $\Sigma$ to
$\Sigma'$ up to simultaneous relabeling of the coordinates and
matrix indices, with the frozen variables identified. In the
\emph{labeled exchange graph} we keep the labels as part of each
seed and join two seeds by an edge for each mutation between them.

We use two rings of functions in the field $\C(\mathbf x)$,
the \emph{mixed Laurent ring} and the \emph{Laurent ring}
\[ \Lp(\Sigma)=\C[x_j^{\pm1}:j\in I_{\mathrm{mut}}][x_f:f\in I_{\mathrm{fr}}],\qquad \Li(\Sigma)=\C[x_j^{\pm1}:j\in I]. \]
We call $\Spec\Lp(\Sigma)$ the \emph{mixed Laurent chart}.
The corresponding \emph{upper cluster algebras} are
\[ \Up(\Sigma)=\bigcap_{\Sigma'\sim\Sigma}\Lp(\Sigma'),\qquad \Ui(\Sigma)=\bigcap_{\Sigma'\sim\Sigma}\Li(\Sigma'). \]
The \emph{upper bound} is the intersection of the mixed Laurent
rings of $\Sigma$ and its one-step mutations. The \emph{cluster
algebra} $\cA(\Sigma)$ is generated over $\C$ by the coordinates of
all seeds in the mutation class. The Laurent phenomenon gives
$\cA(\Sigma)\subseteq\Ui(\Sigma)$ \cite[Corollary~1.12]{BFZ}.
We recover $\Up(\Sigma)$ from $\Ui(\Sigma)$ by imposing one
valuation inequality for each frozen variable
\cite[Lemmas~2.3.1 and~2.4.2, Corollary~2.3.2]{FranconeLifting}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:frozen-coordinate-valuations}
For $f\in I_{\mathrm{fr}}$, let $v_f$ be the order of vanishing
along $x_f=0$ in the initial mixed Laurent chart, and let
$\OO_{v_f}$ be its valuation ring. In every seed, $v_f$ takes a
nonzero Laurent polynomial to the least exponent of $x_f$ in its
expansion. For $R=\Up(\Sigma)$ and $b=\prod_{f\in I_{\mathrm{fr}}}x_f$,
we have
\[ R=\Ui(\Sigma)\cap\bigcap_{f\in I_{\mathrm{fr}}}\OO_{v_f},\qquad R[b^{-1}]=\Ui(\Sigma). \]
Each $x_f$ is prime in $R$, with $x_fR=\{a\in R:v_f(a)\ge1\}$.
\end{lemma}

\begin{proof}
Fix $f$. The other initial coordinates are units in $\OO_{v_f}$
with algebraically independent residues. Reducing the exchange
numerator modulo $x_f$ leaves either one monomial or a nonzero
sum of two monomials. Thus the new coordinate is again a unit,
and the change of residue coordinates is birational. Inductively,
the residues remain algebraically independent. In particular, the
terms of least $x_f$-exponent in a Laurent polynomial cannot cancel
after we divide by that power of $x_f$ and pass to residues.

In each seed the mixed Laurent ring is the intersection of its
Laurent ring with all the $\OO_{v_f}$. Intersecting over the seeds
gives the first equality. A single power of $b$ clears the finitely
many frozen poles of any element of $\Ui(\Sigma)$, giving the second.
Division by $x_f$ lowers $v_f$ by one and leaves all the other
frozen valuations unchanged. This proves the description of $x_fR$
and hence its primality.
\end{proof}

Every cluster variable has nonnegative frozen orders in a seed
containing it. The lemma therefore gives the Laurent phenomenon
with polynomial frozen variables, $\cA(\Sigma)\subseteq\Up(\Sigma)$
\cite[Theorem~2.6]{Francone}. See also
\cite[Proposition~11.2]{FZ} for the original coefficient hypotheses.

An assignment of degrees in a lattice $\Gamma$ makes the seed
\emph{homogeneous} if the two monomials on the right of
\eqref{eq:exchange-convention} have the same degree for every $k$,
or equivalently if $\sum_j B_{kj}\deg x_j=0$ for every $k$.
The exchange relation determines the degree of $x_k'$, and the
matrix mutation rule preserves homogeneity. For a $\Gamma$-graded
algebra, a \emph{positive integral coarsening} is a homomorphism
$h:\Gamma\to\Z$ for which the induced grading is nonnegative with
degree-zero part $\C$.

\subsection{The canonical degree}

The logarithmic volume form of a seed changes only by a sign
under mutation. Multiplication by the product of the frozen variables
cancels its poles along the frozen divisors. We use the first exchange
at each mutable index to control the remaining poles. Comparing the
resulting form with a generator of the canonical sheaf in codimension
one then gives a criterion for equality with the upper cluster algebra.

We write $d\log g=dg/g$ for $g\ne0$ and give $dg$ the degree
of $g$ for every homogeneous function $g$. On a normal
variety, we compute the divisor of a rational top form on the smooth
locus, which contains every point of codimension one. An integer
vector is \emph{primitive} if its entries have greatest common divisor one.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:volume-criterion}
Let $R=\bigoplus_{d\ge0}R_d$ be a finitely generated normal
$\C$-domain with $R_0=\C$. Suppose that $\Spec R$ admits a
homogeneous rational top form $\Omega$ of degree $\kappa$ with
$\divisor(\Omega)=0$. Let $z_1,\ldots,z_N$ be pairwise
nonassociated homogeneous prime elements of $R$ that are
algebraically independent and generate $\Frac R$ over $\C$.

Let $\Sigma$ be a seed on these coordinates with mutable indices
$1,\ldots,\ell$. Suppose its extended exchange matrix has rank
$\ell$, each row is primitive, and $z_i'\in R$ for $1\le i\le\ell$.
Then
\[ \sum_{j=\ell+1}^N\deg z_j\ge\kappa. \]
The following conditions are equivalent.
\begin{enumerate}
\item[(i)] $\sum_{j=\ell+1}^N\deg z_j=\kappa$.
\item[(ii)] $R=\Lp(\Sigma)\cap\bigcap_{i=1}^{\ell}\Lp(\mu_i\Sigma)$.
\item[(iii)] $R=\Up(\Sigma)$.
\end{enumerate}
When these conditions hold, $R$ is factorial. The initial and
adjacent mixed Laurent charts are open in $\Spec R$, and their
union has complement of codimension at least two.
\end{theorem}

\begin{proof}
Write $b=\prod_{j>\ell}z_j$ and consider the form
\[ \eta=b\,d\log z_1\wedge\cdots\wedge d\log z_N =\frac{dz_1\wedge\cdots\wedge dz_N}{z_1\cdots z_\ell}. \]
We first show that $\eta$ is regular in codimension one. Its only
possible poles are the prime divisors $(z_i)$ with $i\le\ell$.
Fix such an $i$ and write $z_i z_i'=P_i=M_++M_-$.
In the discrete valuation ring $R_{(z_i)}$ write $z_i'=z_i^a v$,
where $a\ge0$ and $v$ is a unit. All $z_k$ with $k\ne i$ are
units. Choose $j$ with $B_{ij}\ne0$. In logarithmic coordinates
the coefficient of $d\log z_j$ in $dP_i$ is
$[B_{ij}]_+M_++[-B_{ij}]_+M_-$. Its residue is $B_{ij}M_+\ne0$
because $M_-\equiv-M_+\pmod{z_i}$.
Wedging $dP_i=d(z_i^{a+1}v)$ with
$dz_i$ and all $d\log z_k$ for $k\ne i,j$ gives
\begin{equation}\label{eq:recognition-local-form}
 \eta=u z_i^a\,dz_i\wedge dv\wedge\bigwedge_{k\ne i,j}d\log z_k,
 \qquad u\in R_{(z_i)}^\times.
\end{equation}
This proves regularity. By normality, $\eta/\Omega$ is a nonzero
element of $R$ of degree $\sum_{j>\ell}\deg z_j-\kappa$. This
degree is nonnegative, proving the inequality. Under (i) it is
zero, so $\eta/\Omega\in\C^\times$. In particular, $\eta$ generates
the canonical sheaf at every point of codimension one.

We will use this nonvanishing to show that divisors map to
divisors in the cluster charts. Let $\mf{p}$ be a height-one
prime of $R$. Suppose $y_1,\ldots,y_N\in R_{\mf{p}}$ are
algebraically independent and their differentials have wedge product
generating the module of top forms at $\mf{p}$. Then
$\mf{p}R_{\mf{p}}$ contracts to a height-one prime of
$\C[y_1,\ldots,y_N]$. Indeed, $\Spec R$ is smooth at $\mf{p}$,
so the $dy_j$ form a basis of the module of differentials there.
Their images span the differentials of the residue field over
$\C$, a space of dimension $N-1$. In characteristic zero the
residues of the $y_j$ therefore generate a field of transcendence
degree $N-1$. This proves the assertion, which remains valid
after inverting any $y_j$ that are units at $\mf{p}$.

We now identify the initial chart. Write $L=\Lp(\Sigma)$ and
$A=R[(z_1\cdots z_\ell)^{-1}]$. Clearly $L\subseteq A$.
Since $R^\times=\C^\times$ and the $z_i$ are prime, the units of $A$
are precisely the scalar Laurent monomials in $z_1,\ldots,z_\ell$.
Suppose that $f/g\in A$ with $f,g\in L$ coprime and that $g$ has
an irreducible factor $p$ in $L$. Then $p$ is a nonunit in $A$,
so some height-one prime of $A$ contains it. At this prime
$dz_1\wedge\cdots\wedge dz_N$ is a unit multiple of $\eta$.
By the preceding argument the prime contracts to $(p)$ in $L$.
It also contains $f=g(f/g)$, contradicting coprimality. Thus
$A=L$, and Nagata's theorem implies that $R$ is factorial
\cite[Theorem~1.19]{GELS}.

Next fix $i\le\ell$ and write $L_i=\Lp(\mu_i\Sigma)$.
By \eqref{eq:recognition-local-form}, nonvanishing of $\eta$
at $(z_i)$ forces $a=0$. In particular, $z_i'$ is a unit there
and $L_i\subseteq R_{(z_i)}$. Replacing $d\log z_i$ by
$d\log z_i'=d\log P_i-d\log z_i$ changes $\eta$ by a sign,
since $P_i$ is independent of $z_i$. Thus the wedge of the
ordinary differentials of the adjacent coordinates also generates
the module of top forms at $(z_i)$. It follows that the maximal
ideal of $R_{(z_i)}$ contracts to a height-one prime of $L_i$
containing $P_i$.

The polynomial $P_i$ is irreducible in $L_i$. Indeed, inverting
the frozen variables makes it a unit times $1+w$, where $w$ is
a Laurent coordinate after a unimodular change of basis, by
primitivity of the exchange row. No frozen variable divides both
monomials of $P_i$. Hence the contraction is $(P_i)$, and the
local inclusion of discrete valuation rings with the same fraction
field gives $R_{(z_i)}=(L_i)_{(P_i)}$. Since
$L[P_i^{-1}]=L_i[P_i^{-1}]$, the only possible pole of an element
of $L$ on $\Spec L_i$ is along $(P_i)$. By normality we obtain
\[ R=L\cap\bigcap_{i=1}^{\ell}R_{(z_i)}=L\cap\bigcap_{i=1}^{\ell}L_i. \]
This proves (ii). Since the extended exchange matrix has full row
rank, the upper bound equals $\Up(\Sigma)$ by
\cite[Theorem~2.8]{Francone}, proving (iii).

Conversely, suppose (ii) or (iii) holds. For each initial or
adjacent seed, $R$ lies in its mixed Laurent ring and contains its
coordinates. Localizing $R$ at the mutable coordinates of the seed
therefore gives that ring. The initial chart misses only the
divisors $(z_i)$, $i\le\ell$, in codimension one. If the adjacent
$i$-chart also missed the generic point of $(z_i)$, we would have
$z_i'\in z_iR$, hence
$z_i'/z_i=(z_i')^2/P_i\in L_i$. This is impossible because
$z_i'$ is a unit in $L_i$ and $P_i$ is a nonunit.

On each of these charts $\eta$ is, up to sign, the wedge of
logarithmic differentials in the mutable coordinates and ordinary
differentials in the frozen coordinates. The charts cover all
points of codimension one, so $\divisor(\eta)=0$. By normality,
$\eta/\Omega$ is a unit of $R$ and hence constant. Comparing
degrees gives (i).
\end{proof}

\begin{example}
Primitivity is essential even for a polynomial ring.
Take $R=\C[x,u,y]$, with $\deg x=\deg u=1$ and $\deg y=2$.
Set $z=(xu-y)/\mathrm i$, where $\mathrm i^2=-1$.
Let $x$ be mutable and $y,z$ frozen, with exchange
$xx'=y^2+z^2$. The three coordinates are pairwise nonassociated
primes, algebraically independent, and generate $\Frac R$.
The exchange quotient is $x'=u(y-\mathrm i z)\in R$, and
$\deg y+\deg z=\deg(dx\wedge du\wedge dy)=4$. But the exchange
row $(0,2,-2)$ is divisible by two. In the adjacent chart
$u=(y+\mathrm i z)/x=x'/(y-\mathrm i z)$ has a pole along
$y-\mathrm i z=0$, so (ii) fails.
\end{example}

\subsection{Factoriality and two cluster charts}

Let $\Sigma$ have full rank and let $R$ be a subalgebra with
$\cA(\Sigma)\subseteq R\subseteq\Up(\Sigma)$.
We first record a version of the irreducibility
argument of \cite[Theorem~2.35]{CaoKellerQin} for polynomial
frozen variables.

\begin{lemma}\label{lem:cluster-coordinate-primality}
A Laurent monomial in any reachable seed belongs to $R$ only if
all its exponents are nonnegative. If $R$ is factorial, every
coordinate of every reachable seed is prime in $R$.
\end{lemma}

\begin{proof}
The mixed Laurent ring of the seed excludes negative frozen
exponents. A negative exponent at a mutable position would give
a positive power of the exchange binomial in the denominator
after mutation there. Full row rank is invariant under mutation,
so the corresponding exchange row is nonzero. The two terms of
the binomial are therefore distinct, and the binomial cannot
divide a monomial even in the Laurent ring with all variables
inverted. This contradicts regularity in the adjacent chart.

Suppose a coordinate factors in $R$. In the Laurent ring with
all coordinates inverted, both factors are units, hence scalar
multiples of Laurent monomials. All their exponents are
nonnegative by the first assertion. Since their exponent vectors
sum to a coordinate vector, one factor is a scalar. The first
assertion also excludes the inverse of the coordinate from $R$.
This proves irreducibility, hence primality when $R$ is factorial.
\end{proof}

\begin{proposition}\label{prop:frozen-primes-class-group}
Let $R=\Up(\Sigma)$ and suppose the exchange matrix has full
row rank. Then $R$ is a Krull domain with divisor class group
\[ \Cl(R)\simeq\Z^{\sum_{k\in I_{\mathrm{mut}}}(c_k-1)}, \qquad c_k=\gcd\{|B_{kj}|:j\in I\}. \]
Thus $R$ is factorial precisely when every exchange row is primitive.
\end{proposition}

\begin{proof}
By the full-rank upper-bound theorem \cite[Theorem~2.8]{Francone},
$R$ is the intersection of the mixed Laurent rings of the initial
seed and its one-step mutations. These rings are factorial and have
the same fraction field. Their intersection is Krull, since the
union of finitely many families of discrete valuations of finite
character still has finite character.

Localizing this finite intersection at the product of the frozen
variables gives $\Ui(\Sigma)$ by
Lemma~\ref{lem:frozen-coordinate-valuations}. Thus $\Ui(\Sigma)$
is the intersection of the corresponding Laurent rings, the
\emph{starfish condition} of
\cite[Definition~2.13]{PompiliClassGroups}.

Inverting the frozen variables removes only principal prime divisors.
Nagata's exact sequence therefore identifies $\Cl(R)$ with
$\Cl(\Ui(\Sigma))$. In Pompili's class group formula
\cite[Theorem~4.8]{PompiliClassGroups} each exchange binomial
contributes its number of distinct irreducible factors minus one.
The two monomials have disjoint support, so inverting the mutable
variables removes no irreducible factor. In the Laurent ring the
binomial at $k$ is a unit times $1+x^{c_k a}$ for a primitive
vector $a$. A unimodular change of coordinates takes $x^a$ to one
variable. Thus the binomial has exactly $c_k$ distinct irreducible
factors over $\C$. This proves the formula and gives the factoriality
criterion of \cite[Theorems~4.9 and~4.13]{CaoKellerQin} with
polynomial frozen variables.
\end{proof}

\begin{corollary}\label{cor:two-mixed-laurent-charts}
Suppose the exchange matrix has full row rank and primitive
rows. If two reachable seeds
$\Sigma_1,\Sigma_2$ have no common mutable cluster variable,
then
\[ \Up(\Sigma)=\Lp(\Sigma_1)\cap\Lp(\Sigma_2). \]
Their mixed Laurent charts cover $\Spec\Up(\Sigma)$ in
codimension one.
\end{corollary}

\begin{proof}
Let $R=\Up(\Sigma)$ and let $s_i$ be the product of the mutable
coordinates of $\Sigma_i$. Since $R$ contains the coordinates of
$\Sigma_i$ and lies in $\Lp(\Sigma_i)$, we have
$\Lp(\Sigma_i)=R[s_i^{-1}]$. Proposition~\ref{prop:frozen-primes-class-group}
and Lemma~\ref{lem:cluster-coordinate-primality} show that $R$ is
factorial and each factor of $s_i$ is prime. Distinct mutable
variables are nonassociated even after inverting the frozen variables
\cite[Lemma~4.22]{CaoKellerQin}. Hence $s_1$ and $s_2$ are coprime.
It follows that the two localizations intersect in $R$ and that no
height-one prime contains both products. For the formula with
invertible frozen variables, see \cite[Theorem~4.23]{CaoKellerQin}.
\end{proof}

\section{Cox rings and birational morphisms}\label{sec:cox}

\subsection{Boundary divisors and minimal lifts}

Let $Y$ be a normal projective variety with Weil divisor class
group $\Cl(Y)$. Fix a nonempty open subset $C\subseteq Y$ with
$\Cl(C)=0$ and
$\C[C]^\times=\C^\times$, where $\C[C]=\Gamma(C,\OO_C)$.
We call the prime divisors $D_1,\ldots,D_d$ in $Y\setminus C$
the \emph{boundary divisors}. Their classes freely generate
$\Cl(Y)$. Indeed, every Weil divisor becomes principal on $C$,
and a rational function whose divisor is supported on the boundary
restricts to a unit on $C$ by normality.

For $\mathbf m\in\Z^d$, write $D(\mathbf m)=\sum_a m_aD_a$ and
$\bs{\tau}^{\mathbf m}=\prod_a\tau_a^{m_a}$ in independent
variables $\tau_1,\ldots,\tau_d$. For a Weil divisor $D$, we write
$\OO_Y(D)$ for the rank-one reflexive sheaf of rational functions
$g$ satisfying $\divisor(g)+D\ge0$ on their domain, together with
the zero section. Following \cite[Construction~1.4.1.1]{ADHL},
we write the \emph{Cox ring} in the boundary basis as
\[ R(Y)=\Cox(Y)=\bigoplus_{\mathbf m\in\Z^d} H^0(Y,\OO_Y(D(\mathbf m)))\,\bs{\tau}^{\mathbf m}\ \subseteq\ \C[C][\tau_1^{\pm1},\ldots,\tau_d^{\pm1}]. \]
We call $\Spec R(Y)$ the \emph{total coordinate space} of $Y$.
Sections multiply as rational functions. We also write
$\OO_Y(\lambda)$ for $\OO_Y(D(\mathbf m))$ when
$\lambda=[D(\mathbf m)]$, and identify $R(Y)_\lambda$ with
$H^0(Y,\OO_Y(\lambda))$ by omitting $\bs{\tau}^{\mathbf m}$.
The element $\tau_a$ is the \emph{canonical section} of $D_a$,
represented by the constant function $1$.

For $0\ne f\in\C[C]$, membership in the Cox ring is equivalent
to a finite set of valuation inequalities,
\[ f\bs{\tau}^{\mathbf m}\in R(Y)\quad\Longleftrightarrow\quad m_a\ge-\ord_{D_a}(f)\quad(1\le a\le d). \]
We call $\wtd{f}=f\bs{\tau}^{\nu(f)}$ with
$\nu(f)_a=-\ord_{D_a}(f)$ the \emph{minimal homogeneous lift} of
$f$. Its degree may have negative entries. It is the unique
homogeneous lift of $f$ divisible by none of the $\tau_a$.

We use Francone's \emph{minimal monomial lifting} of seeds
\cite{FranconeLifting,Francone}. Let $(\mathbf f,B_C)$ be a seed
in $\C(C)$ whose coordinates $f_1,\ldots,f_N$ are regular on $C$,
and let $\nu$ be the matrix with columns $\nu(f_j)$. The lifted
seed has coordinates $x_j=\wtd{f}_j$ and additional frozen
variables $\tau_1,\ldots,\tau_d$. The degree matrix
$(\nu\mid\mathrm{Id}_d)$ and homogeneity uniquely determine the
extended exchange matrix
\[ \wtd{B}=(B_C\mid-B_C\nu^{\mathsf T}). \]
Indeed, each row of $\wtd{B}$ must pair to zero with every
row of the degree matrix.

For each mutable $k$, write $B_{kj}$ for the entries of $B_C$ and
define the degree vectors
\[ v_k^\pm=\sum_j[\pm B_{kj}]_+\nu(f_j),\qquad a_k=\max(v_k^+,v_k^-), \]
where we take the maximum coordinatewise. The extra columns supply
the powers $\bs{\tau}^{a_k-v_k^\pm}$ that give both exchange
monomials degree $a_k$. Thus $x_k'=\bs{\tau}^{a_k-\nu(f_k)}f_k'$.
If $f_k'$ is regular on $C$, the valuation inequality for the sum
of the two exchange monomials on $C$ gives
$\nu(f_k')\le a_k-\nu(f_k)$. Hence $x_k'$ belongs to the Cox ring.
Strict inequality in component $a$ means precisely that $\tau_a$
divides $x_k'$. Equality of the Cox ring with the upper cluster
algebra rules out such factors after any sequence of mutations.

The following divisorial version of Francone's lifting results
\cite[Corollaries~3.0.14 and~4.0.11]{FranconeLifting} requires no
rank assumption on the exchange matrix.

\begin{proposition}\label{prop:minimal-lifting-mutation}
Let $\Sigma$ be a seed of regular functions on $C$ and let
$\wtd{\Sigma}$ be its minimal lift with the $\tau_a$ adjoined
as polynomial frozen variables. If $R(Y)=\Up(\wtd{\Sigma})$,
then minimal lifting commutes with every sequence of mutations.
It identifies the labeled exchange graphs of the two patterns,
with the boundary variables fixed.
\end{proposition}

\begin{proof}
Mutation preserves homogeneity, and setting every $\tau_a=1$
recovers the exchanges on $C$. By the Laurent phenomenon every
mutable coordinate $X$ in a lifted seed belongs to $R(Y)$.
Thus $X=\bs{\tau}^{\mathbf m}f$ for some $\mathbf m\in\Z^d$,
where $f\in\C[C]$ is the corresponding coordinate on $C$.

In the mixed Laurent ring of this seed, $X$ is a unit and each
$\tau_a$ is a nonunit. The ring contains $R(Y)$, so no $\tau_a$
divides $X$ in $R(Y)$. Hence $m_a=-\ord_{D_a}(f)$ for every $a$.
This proves minimality for the mutable coordinates. The frozen
coordinates are unchanged.

If $B'$ denotes the new cell matrix and $\nu'$ records the degrees
of the minimal lifts, homogeneity forces the new exchange matrix
to be $\bigl(B'\mid-B'(\nu')^{\mathsf T}\bigr)$. Hence two mutation
paths ending at the same labeled seed on $C$ also end at the same
lifted seed. Specialization gives the inverse correspondence,
and both operations commute with relabeling.
\end{proof}

The class group grading of $R(Y)$ admits a positive integral
coarsening. For $n=\dim Y>0$, choose an ample Cartier divisor $H$.
The homomorphism $[D]\mapsto D\cdot H^{n-1}$ is positive on
every nonzero effective divisor class. Every class with a nonzero
section is effective, and $H^0(Y,\OO_Y)=\C$ by projectivity.
For $n=0$ the Cox ring is $\C$.

\subsection{Contraction of boundary divisors}

Under a proper birational morphism, the inequalities for the
exceptional divisors disappear. Hausen, Keicher, and Laface
describe the resulting map on Cox rings and compute its kernel
under a finite generation hypothesis
\cite[Proposition~2.2]{HausenKeicherLaface}. In the boundary basis
we can compute the kernel and the localization directly, without
assuming finite generation.

\begin{proposition}\label{prop:cox-birational-specialization}
Let $p:X\to Y$ be a proper birational morphism of normal projective
varieties. Suppose that $p$ identifies an open subset of $X$ with
an open subset of $Y$, both denoted by $C$, and that
$\Cl(C)=0$ and $\C[C]^\times=\C^\times$. Let $D_1,\ldots,D_d$ be
the boundary divisors of $Y$, with strict transforms $\wtd{D}_a$
on $X$, and let $E_1,\ldots,E_e$ be the exceptional prime divisors
of $p$. Then
\[ \Cl(Y)=\bigoplus_{a=1}^d\Z[D_a],\qquad \Cl(X)=\bigoplus_{a=1}^d\Z[\wtd{D}_a]\oplus\bigoplus_{b=1}^e\Z[E_b]. \]
Write $\tau_a$ for the canonical sections of $D_a$ and
$\wtd{D}_a$ in the respective Cox rings, and $\sigma_b$ for
the canonical section of $E_b$. The map
\[ q_p:\Cox(X)\longrightarrow\Cox(Y),\qquad f\bs{\tau}^{\mathbf m}\bs{\sigma}^{\mathbf n}\longmapsto f\bs{\tau}^{\mathbf m} \]
is surjective, respects degrees under $p_*:\Cl(X)\to\Cl(Y)$,
and has kernel $(\sigma_1-1,\ldots,\sigma_e-1)$. These maps
commute with composition over $C$. Moreover,
\begin{equation}\label{eq:cox-contraction-localization}
 \Cox(X)[\sigma_1^{-1},\ldots,\sigma_e^{-1}]
 =\Cox(Y)[\sigma_1^{\pm1},\ldots,\sigma_e^{\pm1}]
\end{equation}
inside $\C(C)(\bs{\tau},\bs{\sigma})$.
\end{proposition}

\begin{proof}
Since $Y$ is normal, $p$ is an isomorphism over the generic point
of every prime divisor of $Y$ \cite[Tag~0BFP]{Stacks}.
Consequently $D_a$ and $\wtd{D}_a$ determine the same
valuation, and the other boundary divisors of $X$ are precisely
the $E_b$. This gives the claimed bases and describes $p_*$ as
projection onto the first $d$ coordinates.

For $0\ne f\in\C[C]$, the expression
$f\bs{\tau}^{\mathbf m}\bs{\sigma}^{\mathbf n}$
belongs to $\Cox(X)$ exactly when
\[ \ord_{D_a}(f)+m_a\ge0\quad(1\le a\le d),\qquad \ord_{E_b}(f)+n_b\ge0\quad(1\le b\le e). \]
The first set of inequalities says that $f\bs{\tau}^{\mathbf m}$
belongs to $\Cox(Y)$. Given such a section, we can always choose
$\mathbf n$ satisfying the second set. This proves surjectivity
and \eqref{eq:cox-contraction-localization}.

We compute the kernel in each $\Cl(Y)$-degree $\mathbf m$.
An element of the kernel of that degree is a finite sum
$\sum_{\mathbf n}f_{\mathbf n}\bs{\tau}^{\mathbf m}
\bs{\sigma}^{\mathbf n}$ with $\sum_{\mathbf n}f_{\mathbf n}=0$.
Choose $\mathbf N$ dominating every exponent $\mathbf n$
coordinatewise. Modulo $(\sigma_1-1,\ldots,\sigma_e-1)$, we may
multiply each summand by $\bs{\sigma}^{\mathbf N-\mathbf n}$.
The resulting sum vanishes. The reverse inclusion follows by
evaluation. For a composite of two morphisms, the two evaluations
set precisely the exceptional sections of the composite equal to one.
\end{proof}

We now show that this specialization preserves equality with
the upper cluster algebra. The key point is that the same monomial
in the exceptional sections clears poles in every mixed Laurent
chart. We use no rank assumption on either exchange matrix.
For the corresponding Laurent extension of upper cluster algebras
under monomial lifting, compare
\cite[Theorem~3.0.15 and Question~3.0.16]{FranconeLifting}.

\begin{theorem}\label{thm:cluster-contraction-descent}
In the setting of Proposition~\ref{prop:cox-birational-specialization},
let $\Sigma_X$ and $\Sigma_Y$ be the minimal homogeneous lifts of
a seed of regular functions on $C$, with all boundary sections frozen.
Then
\[ \Cox(X)=\Up(\Sigma_X)\quad\Longrightarrow\quad\Cox(Y)=\Up(\Sigma_Y). \]
Equality with the upper bound also descends. More generally, for
any nonempty collection of mutation sequences, if the corresponding
mixed Laurent rings intersect in $\Cox(X)$, then those for the same
sequences on $Y$ intersect in $\Cox(Y)$.

At every seed, deleting the exceptional frozen columns from the
exchange matrix on $X$ gives the exchange matrix on $Y$.
Under any of the stated equalities on $X$, the map $q_p$ sends
each exceptional section to one and every other coordinate to the
corresponding coordinate on $Y$.
\end{theorem}

\begin{proof}
Let $S$ be the multiplicative system generated by the $\sigma_b$.
Write $L_{X,t}$ and $L_{Y,t}$ for the mixed Laurent rings obtained
by a mutation sequence $t$. Deleting the exceptional columns gives
the required matrix initially, since the valuations at the strict
transforms are unchanged. Deletion commutes with matrix mutation.

For every index $j$ other than those of the exceptional sections,
let $\mathbf n_{j,t}$ be the exceptional part of the degree of
the coordinate $x_{j,t}^X$. We claim that
$x_{j,t}^X=\bs{\sigma}^{\mathbf n_{j,t}}x_{j,t}^Y$.
This holds for the initial lifts. At each mutation the two exchange
monomials have the same exceptional degree. Factoring out their
common Laurent monomial in $\bs{\sigma}$ leaves the exchange
numerator on $Y$, which proves the claim by induction. Thus
\begin{equation}\label{eq:chart-contraction-localization}
 S^{-1}L_{X,t}=L_{Y,t}[\sigma_1^{\pm1},\ldots,\sigma_e^{\pm1}].
\end{equation}

Let $T$ be any nonempty collection of sequences. For each $b$ write
$v_b$ for the frozen valuation of $\sigma_b$. If $0\ne h$ belongs
to every $S^{-1}L_{X,t}$ for $t\in T$, multiplying it by
$\prod_b\sigma_b^{\max(0,-v_b(h))}$ places it in every $L_{X,t}$
by Lemma~\ref{lem:frozen-coordinate-valuations}. Therefore
localization commutes with this intersection. On the right of
\eqref{eq:chart-contraction-localization}, we may intersect
coefficientwise because the $\sigma_b$ are algebraically
independent over $\C(C)(\bs{\tau})$. We obtain
\[ S^{-1}\!\left(\bigcap_{t\in T}L_{X,t}\right)=\left(\bigcap_{t\in T}L_{Y,t}\right)[\sigma_1^{\pm1},\ldots,\sigma_e^{\pm1}]. \]
If $\bigcap_{t\in T}L_{X,t}=\Cox(X)$, comparing the components of
exceptional degree zero here and in
\eqref{eq:cox-contraction-localization} proves the desired equality
on $Y$. By the Laurent phenomenon all seed coordinates on $X$
belong to this intersection. Setting each $\sigma_b=1$ in the
monomial identity for $x_{j,t}^X$ gives $q_p(x_{j,t}^X)=x_{j,t}^Y$
for each nonexceptional coordinate.
\end{proof}

\section{Bott--Samelson and Schubert Cox rings}\label{sec:schubert}

Let $G$ be the minimal simply connected Kac--Moody group of a
symmetrizable generalized Cartan matrix $A=(a_{ij})_{i,j\in I_0}$.
We follow the conventions of \cite{Kumar}. Fix opposite Borel subgroups
$B^\pm=TU^\pm$ with common Cartan subgroup $T$ and a pinning with
simple root homomorphisms $u_{\pm i}\colon\mb{G}_a\to G$.
Write $W$ for the Weyl group, $s_i$ for its simple reflections,
$\alpha_i$ for the simple roots and $\alpha_i^\vee$ for the simple
coroots. We take $a_{ij}=\innerprod{\alpha_j,\alpha_i^\vee}$ and
choose positive rational numbers $t_i$ with $a_{ij}/t_i=a_{ji}/t_j$.
Equivalently, we normalize the invariant form on each component
so that $t_i=2/(\alpha_i,\alpha_i)$.
We use the standard realization, including the additional Cartan
directions when $A$ is singular, so the simple roots are linearly
independent. Choose fundamental weights $\Lambda_i$ and set
$\rho=\sum_{i\in I_0}\Lambda_i$.

For $J\subseteq I_0$, let $P_J\supseteq B^+$ be the standard parabolic,
$W_J=\innerprod{s_j:j\in J}$ and $W^J$ the set of minimal
representatives of $W/W_J$. We abbreviate $P_{\{i\}}$ to $P_i$.
For $w\in W^J$, the \emph{Schubert variety}
$X_w^{P_J}=\br{B^+\dot w P_J/P_J}$ is normal and projective,
with open cell $C_w=B^+\dot w P_J/P_J\simeq\mb{A}^{\ell(w)}$.
We use $\le$ for the Bruhat order on $W$ and the induced order on
the minimal coset representatives. Here $\ell$ denotes Coxeter
length and $\dot w$ is the product,
along any reduced expression for $w$, of the representatives
$\dot s_i=u_i(-1)u_{-i}(1)u_i(-1)$. These satisfy the braid
relations \cite[(A.5)]{ShenWeng}.

\subsection{Words and their minors}

Let $\mathbf i=(i_1,\ldots,i_N)$ be a word in $I_0$, possibly
nonreduced. Its \emph{Bott--Samelson variety} is
\[ Z_{\mathbf i}=P_{i_1}\mathbin{\times^{B^+}}\cdots\mathbin{\times^{B^+}}P_{i_N}/B^+. \]
This is an iterated $\mb{P}^1$-bundle. Its \emph{standard boundary
divisor} $D_k$ is the locus where the $k$-th factor lies in $B^+$.
The complement $C_{\mathbf i}$ of their union is an affine space
with coordinates $z_1,\ldots,z_N$ given by
\[ (z_1,\ldots,z_N)\longmapsto [q_{i_1}(z_1),\ldots,q_{i_N}(z_N)],\qquad q_i(z)=u_i(z)\dot s_i. \]
Write $g_{\le k}=q_{i_1}(z_1)\cdots q_{i_k}(z_k)$ and
$w_{\le k}=s_{i_1}\cdots s_{i_k}$, using ordinary multiplication.
The subscript $<k$ means that we stop just before $k$.
Empty products are identities, and the empty word gives a point
with Cox ring $\C$.

For a dominant integral weight $\lambda$, let $\Delta_\lambda(g)$
be the coefficient of a highest weight vector $v_\lambda$ in
$gv_\lambda$ in the integrable irreducible module $V(\lambda)$.
We use the \emph{generalized minors}
$\Delta_{u\lambda,v\lambda}(g)=\Delta_\lambda(\dot u^{-1}g\dot v)$
for $u,v\in W$. Our \emph{word minors} are
\[ f_k=\Delta_{\Lambda_{i_k}}(g_{\le k})\qquad(1\le k\le N). \]

Write $p(k)$ and $s(k)$ for the previous and next occurrences of
$i_k$, with values $-\infty$ and $+\infty$ when absent. A position
$k$ is \emph{terminal} if $s(k)=+\infty$. We freeze the terminal
positions and mutate at all others. Let $e_1,\ldots,e_N$ be the
standard basis of $\Z^N$ and set $e_{-\infty}=0$. Define a lower
unitriangular matrix $L_{\mathbf i}$ with rows $r_k$ and the
\emph{word matrix} $B=B_{\mathbf i}$ with mutable rows $B_k$ by
\[ r_k=e_k^{\mathsf T}+e_{p(k)}^{\mathsf T}+\sum_{j<k<s(j)}a_{i_j i_k}e_j^{\mathsf T},\qquad B_k=r_k-r_{s(k)}. \]
The exchange $f_k f_k'=M_k^+(f)+M_k^-(f)$ has monomials
$M_k^\pm(f)=\prod_j f_j^{[\pm B_{kj}]_+}$.

The last nonzero entry of row $k$ is $-1$ in column $s(k)$.
Ordering the rows and their successor columns by increasing $s(k)$
therefore gives a triangular minor of determinant $\pm1$. In
particular, $B$ has full row rank and primitive rows. This minor
persists when we adjoin boundary columns or delete any of them.

\begin{lemma}\label{lem:arbitrary-word-primes}
The word minors are pairwise nonassociated primes in
$\C[C_{\mathbf i}]$ and form a transcendence basis generating
$\C(C_{\mathbf i})$. They form a seed with exchange matrix $B$,
and every first exchange quotient $f'_k$ belongs to $\C[C_{\mathbf i}]$.
\end{lemma}

\begin{proof}
First, the principal part of $B$ has skew-symmetrizer
$(t_{i_k})_{k\text{ mutable}}$. Indeed, for mutable $k<l$ the
entries $(B_{kl},B_{lk})$ are $(-1,1)$ if $l=s(k)$ and
$(-a_{i_l i_k},a_{i_k i_l})$ if $k<l<s(k)<s(l)$. In all other
cases both entries vanish.

Fix a position $k$ and set $i=i_k$. In $V(\Lambda_i)$ the vectors $v=v_{\Lambda_i}$
and $v'=\dot s_i v$ span the standard representation of the
$i$-th rank-one subgroup. Let $A_i(g)$ be the $2\times2$ matrix
whose columns give the coefficients of $gv,gv'$ along $v,v'$,
respectively, in the weight space decomposition. We use the
generalized determinantal identity \cite[Proposition~2.16]{Williams}
on the derived subgroup of $G$,
\begin{equation}\label{eq:word-determinant}
 \det A_i(g)=\prod_{j\ne i}\Delta_{\Lambda_j}(g)^{-a_{ji}}.
\end{equation}
Indeed, $v\wedge v'$ is a highest weight vector of weight
$2\Lambda_i-\alpha_i$. This weight differs from
$\sum_{j\ne i}(-a_{ji})\Lambda_j$ by a character trivial on the
derived subgroup, and normalized highest matrix coefficients
multiply under addition of weights.

Right multiplication by $q_i(z_k)$ acts on the two
columns by the matrix $\sm{z_k&-1\\1&0}$.
Since every $q_j(z)$ with $j\ne i$ fixes $v$, we obtain
\[ f_k=f_{p(k)}z_k+h_k,\qquad h_k=(A_i(g_{<k}))_{12},\qquad f_{-\infty}=1. \]
These relations recover all $z_k$ successively. We prove primality
by induction on $k$. For a first occurrence the polynomial is monic
linear in $z_k$. Otherwise, by induction $f_{p(k)}$ is prime,
and each factor on the right of \eqref{eq:word-determinant} at
$g_{<k}$ is either one or an earlier minor with a different letter.
None is divisible by $f_{p(k)}$. As the first entry of $A_i(g_{<k})$
is $f_{p(k)}$, the determinant identity implies
$f_{p(k)}\nmid h_k$. Thus $f_k$ is primitive and linear in $z_k$,
hence prime. Its last variable distinguishes it from every earlier
minor, and adjoining the remaining variables preserves primality.

Now suppose $l=s(k)<+\infty$. The two matrices $A_i(g_{\le k})$ and
$A_i(g_{<l})$ have the same first column, say $(f_k,b)^{\mathsf T}$,
because the intervening factors fix $v$. Their upper right entries
are $-f_{p(k)}$ and $f_l-z_l f_k$. Write $P_k,P_l$ for their
respective determinants. Reduction modulo $f_k$ gives
\[ P_k\equiv b f_{p(k)},\qquad P_l\equiv-bf_l,\qquad f_{p(k)}P_l+f_lP_k\equiv0. \]
By \eqref{eq:word-determinant}, $P_k=\prod_{j<k<s(j)}f_j^{-a_{i_j i}}$,
and the same formula with $l$ gives $P_l$. The difference of the
exponent vectors of $f_{p(k)}P_l$ and $f_lP_k$ is $B_k$. Cancelling
their common monomial factor therefore gives $M_k^+(f)$ and
$M_k^-(f)$. This factor is coprime to $f_k$, so $f_k$ divides the
exchange numerator.
\end{proof}

For an integral weight $\lambda$, let $\cL(\lambda)$ denote the
line bundle on $G/B^+$ associated to the $B^+$-character $-\lambda$.
Multiplication of the first $k$ factors defines
$m_k\colon Z_{\mathbf i}\to G/B^+$. Write
$\cL_k(\lambda)=m_k^*\cL(\lambda)$ and $\cL_0(\lambda)=\OO$.
The same recursion for these bundles determines the boundary
coefficients in the exchanges and the anticanonical class.

\begin{lemma}\label{lem:arbitrary-word-degrees}
The minimal lift $x_k$ of $f_k$ has degree
$d_k=[\cL_k(\Lambda_{i_k})]$. In the basis $[D_1],\ldots,[D_N]$
of $\Pic(Z_{\mathbf i})$ its coefficients are
\begin{equation}\label{eq:arbitrary-word-lift}
 \nu_{jk}=
 \begin{cases}
 \innerprod{\Lambda_{i_k},s_{i_k}\cdots s_{i_{j+1}}(\alpha_{i_j}^{\vee})},&j\le k,\\
 0,&j>k.
 \end{cases}
\end{equation}
For the matrix $\nu=(\nu_{jk})$ we have
\begin{equation}\label{eq:arbitrary-word-incidence}
 L_{\mathbf i}\nu^{\mathsf T}=I_N,\qquad
 (B\nu^{\mathsf T})_k=e_k^{\mathsf T}-e_{s(k)}^{\mathsf T}\quad(k\text{ mutable}).
\end{equation}
The degrees of the terminal lifts and the standard boundary classes
sum to $-K_{Z_{\mathbf i}}$.
\end{lemma}

\begin{proof}
The variety $Z_{\mathbf i}$ is smooth, and the boundary basis follows
from Section~\ref{sec:cox} since $C_{\mathbf i}$ is an affine space.
The section of $\cL_k(\Lambda_{i_k})$ defined by the highest matrix
coefficient restricts to $f_k$ in the frame given by $g_{\le k}$.
It is nonzero at the point represented by identity factors, which
lies on every $D_j$. Its zero divisor therefore has no boundary
component, so it gives the minimal lift.

On the prefix of length $k$, the divisor $D_k$ is a section of the
last $\mb{P}^1$-bundle. We use the same notation for classes on
a prefix and their pullbacks to $Z_{\mathbf i}$. We claim that
\begin{equation}\label{eq:prefix-line-bundle-recursion}
 [\cL_k(\lambda)]=\innerprod{\lambda,\alpha_{i_k}^\vee}[D_k]+[\cL_{k-1}(s_{i_k}\lambda)].
\end{equation}
Indeed, the fiber degree of $\cL_k(\lambda)$ is
$m=\innerprod{\lambda,\alpha_{i_k}^\vee}$, so
$\cL_k(\lambda)(-mD_k)$ descends to the preceding prefix.
The tangent space of $P_{i_k}/B^+$ at the identity flag has
weight $-\alpha_{i_k}$, whence the normal bundle of the section
is $\cL_{k-1}(\alpha_{i_k})$. Restriction to this section
identifies the descended bundle with
$\cL_{k-1}(\lambda-m\alpha_{i_k})$, proving
\eqref{eq:prefix-line-bundle-recursion}. Iteration gives
\eqref{eq:arbitrary-word-lift}.

By the recursion, a fundamental line bundle on a prefix depends
only on the last occurrence of its index. A weight pairing trivially
with all simple coroots gives a trivial bundle. With $d_{-\infty}=0$
we thus have
\[ [\cL_{k-1}(\alpha_{i_k})]=2d_{p(k)}+\sum_{j<k<s(j)}a_{i_j i_k}d_j. \]
Since $s_{i_k}\Lambda_{i_k}=\Lambda_{i_k}-\alpha_{i_k}$,
the recursion becomes
\[ d_k+d_{p(k)}+\sum_{j<k<s(j)}a_{i_j i_k}d_j=[D_k]. \]
Writing this equality in the boundary basis gives the first identity
in \eqref{eq:arbitrary-word-incidence}. Subtracting the equality
at $s(k)$ gives the second.

The relative canonical bundle has fiber degree $-2$ and restricts
to the dual normal bundle on the section. Its class is therefore
$-2[D_k]+[\cL_{k-1}(\alpha_{i_k})]$. Applying
\eqref{eq:prefix-line-bundle-recursion} to $\rho$ and inducting
on $k$ gives
\[ -K_{Z_{\mathbf i}}=\sum_{j=1}^N[D_j]+[\cL_N(\rho)]. \]
For a terminal position $k$ we have
$\cL_N(\Lambda_{i_k})=\cL_k(\Lambda_{i_k})$, and indices absent
from the word contribute trivial bundles. Thus the terminal
degrees sum to $[\cL_N(\rho)]$.
\end{proof}

\begin{theorem}\label{thm:arbitrary-word-bott-samelson}
For any word $\mathbf i$, let $\Sigma_{\mathbf i}$ be the minimal
homogeneous lift of the seed of Lemma~\ref{lem:arbitrary-word-primes}
to $\Cox(Z_{\mathbf i})$, with the canonical sections
$\tau_1,\ldots,\tau_N$ of $D_1,\ldots,D_N$ adjoined as frozen
variables. Then
\[ \Cox(Z_{\mathbf i})=\Lp(\Sigma_{\mathbf i})\cap\bigcap_{k\text{ mutable}}\Lp(\mu_k\Sigma_{\mathbf i})=\Up(\Sigma_{\mathbf i}). \]
If the word contains $s$ distinct letters, the seed has $N-s$
mutable and $N+s$ frozen variables. The extended exchange matrix
$\wtd{B}=(B\mid-B\nu^{\mathsf T})$ has full row rank and
primitive rows. The exchanges are
\begin{equation}\label{eq:arbitrary-word-boundary-exchange}
 x_kx_k'=\tau_{s(k)}M_k^+(x)+\tau_kM_k^-(x).
\end{equation}
The frozen degrees sum to $-K_{Z_{\mathbf i}}$. The initial and
adjacent mixed Laurent charts are smooth and cover the total
coordinate space in codimension one.
\end{theorem}

\begin{proof}
The assertion is immediate for $N=0$. For $N>0$ write
$Z=Z_{\mathbf i}$ and $R=\Cox(Z)$. The class group is free,
so $R$ is factorial \cite[Theorem~1.1]{ArzhantsevFactorial}.
Bott--Samelson varieties for arbitrary words are log Fano
\cite[Theorem~A.2]{AndersonEffective}, hence $R$ is finitely
generated \cite[Corollary~5.3]{GOST}. We use the positive integral
coarsening of the class grading from Section~\ref{sec:cox}.

By Lemma~\ref{lem:arbitrary-word-primes}, the lifted minors and
boundary sections form a transcendence basis generating $\Frac R$.
They are the canonical sections of distinct prime divisors, hence
pairwise nonassociated primes in $R$. Indeed, any factorization
of a homogeneous element is homogeneous since the grading group
is free abelian, and such a factorization would decompose its
effective divisor. The first exchange quotients are regular on
$C_{\mathbf i}$ by the same lemma, so their homogeneous lifts
belong to $R$ by the valuation inequality of Section~\ref{sec:cox}.
The boundary columns in \eqref{eq:arbitrary-word-incidence}
give \eqref{eq:arbitrary-word-boundary-exchange}. The minor on the
successor columns proves full row rank and primitivity.

It remains to compute the degree of a rational top form on
$\Spec R$ with divisor zero. Let
$\omega=dz_1\wedge\cdots\wedge dz_N$ and write
$-K_Z=\sum_j\kappa_j[D_j]$. Since $\omega$ is nowhere vanishing on
$C_{\mathbf i}$, independence of the boundary classes implies
$\divisor(\omega)=-\sum_j\kappa_jD_j$. Consider the form
\[ \Omega=\bs{\tau}^{\bs{\kappa}}\,\omega\wedge d\log\tau_1\wedge\cdots\wedge d\log\tau_N. \]
The class degree of $\Omega$ is $-K_Z$. Inverting all $\tau_a$ gives the ring
$\C[C_{\mathbf i}][\tau_1^{\pm1},\ldots,\tau_N^{\pm1}]$, on whose
spectrum $\Omega$ is regular and nowhere vanishing.

At the generic point $\eta_j$ of $D_j$, choose a local equation
$t$ and write $\tau_j=tu_j$ and $\tau_a=u_a$ for $a\ne j$. Then
\[ R_{(\tau_j)}=\OO_{Z,\eta_j}[u_1^{\pm1},\ldots,u_N^{\pm1}]_{(t)}. \]
Indeed, a homogeneous term $f\bs{\tau}^{\mathbf m}$ has
$t$-order $\ord_{D_j}(f)+m_j$, which is positive precisely when
the term is divisible by $\tau_j$ in $R$. Distinct degrees give
distinct $\bs{u}$-monomials, so no cancellation can raise
the minimum order. This gives a local inclusion of discrete valuation
rings with the same fraction field, hence equality. Now
$t^{\kappa_j}\omega$ is a local generator of the canonical bundle
on $Z$, and the summand $dt/t$ of $d\log\tau_j$ wedges to zero
with $\omega$. Thus $\Omega$ has order zero at $(\tau_j)$ as well.

Lemma~\ref{lem:arbitrary-word-degrees} identifies the sum of the
frozen degrees with the degree of $\Omega$, also after coarsening.
Theorem~\ref{thm:volume-criterion} now gives the two ring equalities
and the asserted cover in codimension one.
\end{proof}

We can also read off the individual anticanonical coefficients.
Let $\gamma_j=s_{i_N}\cdots s_{i_{j+1}}\alpha_{i_j}$.
These roots need not be positive. Formula
\eqref{eq:arbitrary-word-lift} gives
\[ -K_{Z_{\mathbf i}}=\sum_{j=1}^N\bigl(1+\innerprod{\rho,\gamma_j^\vee}\bigr)[D_j]. \]

In type $C_2$, take $a_{12}=-2$, $a_{21}=-1$ and the word
$(2,1,2)$. Its minors are $z_1,z_2,z_1z_3-z_2^2$, so the first
mutation replaces $z_1$ by $z_3$. The lifted exchange
$x_1x'_1=\tau_3x_2^2+\tau_1x_3$ exhibits both boundary sections
indexed by the letter $2$.

For a nonreduced example, take $\mathbf i=(1,\ldots,1)$ of length
$n\ge2$ in type $A_1$. Recording the successive flags identifies
$Z_{\mathbf i}$ with $(\mb{P}^1)^n$. Its Cox ring is polynomial
in the homogeneous coordinates $[a_j:b_j]$ of the factors. With
$[a_0:b_0]=[1:0]$ we have $x_j=a_j$ and
$\tau_j=a_{j-1}b_j-b_{j-1}a_j$. The exchanges are
\[ a_ka_k'=\tau_{k+1}a_{k-1}+\tau_ka_{k+1}\qquad(1\le k<n). \]
This example illustrates how several moving coordinates reduce
to one. Before mutation the diagonal positive root operator is
$\sum_{j=1}^n b_j\partial_{a_j}$ up to a common scalar.
Mutate at $1,\ldots,n-1$ in order. At step $k$ the exchange is
\[ a_k b_{k+1}=\tau_{k+1}+b_k a_{k+1}. \]
Indeed, $b_1=\tau_1$. At each step the determinant formula for
$\tau_{k+1}$ identifies the new coordinate at $k$ with $b_{k+1}$.
For $k<n-1$, mutation at $k$ changes the entries in row $k+1$ at
columns $\tau_{k+1}$ and $k$ from $-1,1$ to $0,-1$, respectively.
Thus the next exchange has monomials $\tau_{k+2}$ and $b_{k+1}a_{k+2}$,
as required for induction. In the final seed the only moving
coordinate is $a_n$, and the operator is a scalar multiple of
$b_n\partial_{a_n}$. We prove the general statement in
Section~\ref{sec:roots}.

\subsection{Contractions and partial flag varieties}

\begin{theorem}\label{thm:all-schubert-cox}
Let $p\colon Z_{\mathbf i}\to Y$ be a proper birational morphism
to a normal projective variety that identifies $C_{\mathbf i}$
with an open subset of $Y$. For each standard divisor contracted
by $p$, set its canonical section equal to one and delete its
frozen column from $\Sigma_{\mathbf i}$. The resulting seed
$\Sigma_Y$ satisfies
\[ \Cox(Y)=\Lp(\Sigma_Y)\cap\bigcap_{k\text{ mutable}}\Lp(\mu_k\Sigma_Y)=\Up(\Sigma_Y). \]
In every seed in this mutation class, each coordinate other than
a canonical boundary section is the minimal homogeneous lift of
its restriction to $C_{\mathbf i}$. The frozen degrees sum to
$-K_Y$, and the initial and adjacent mixed Laurent charts cover
the total coordinate space in codimension one.

In particular, for $w\in W^J$ this construction applies to
$Y=X_w^{P_J}$ and any reduced expression $\mathbf i$ for $w$.
Write $w^{\widehat j}$ for the Weyl group product obtained by
deleting position $j$. The boundary section $\tau_j$ survives
precisely when
\[ \ell(w^{\widehat j})=\ell(w)-1\qquad\text{and}\qquad w^{\widehat j}\in W^J. \]
\end{theorem}

\begin{proof}
Applying Theorem~\ref{thm:cluster-contraction-descent} to
Theorem~\ref{thm:arbitrary-word-bott-samelson} gives both ring
equalities and identifies the remaining boundary columns.
Proposition~\ref{prop:minimal-lifting-mutation} gives
minimality after every mutation. Corresponding nonexceptional
divisors give the same orders on rational top forms, so
$p_*K_{Z_{\mathbf i}}=K_Y$. Pushing forward the frozen degrees
gives the formula for their sum.

For the covering assertion, Proposition~\ref{prop:cox-birational-specialization}
gives finite generation of $\Cox(Y)$ and freeness of $\Cl(Y)$.
Hence $\Cox(Y)$ is factorial \cite[Theorem~1.1]{ArzhantsevFactorial}. The initial
mutable coordinates are the canonical sections of distinct prime
divisors, the closures of the minor divisors on $C_{\mathbf i}$.
As in the converse of Theorem~\ref{thm:volume-criterion}, each
mixed Laurent chart is open, and the chart for mutation at $k$
contains the generic point of $(x_k)$. The argument applies after
specialization because $B_{k,s(k)}=-1$ ensures that the exchange
binomial remains a nonunit. These are all the divisors missed by
the initial chart.

For a reduced expression of $w\in W^J$, multiplication followed
by projection to $G/P_J$ is proper and birational and identifies
$C_{\mathbf i}$ with $C_w$ \cite{Kumar}. The image of $D_j$ is
the Schubert variety indexed by the minimal representative modulo
$W_J$ of the \emph{Demazure product} of the deleted word
\cite[Section~4]{AndersonEffective}. This product multiplies
successively on the right by a simple reflection only when the
length increases. Hence the image has dimension $\ell(w)-1$
exactly when the deleted word is reduced and its product belongs
to $W^J$.
\end{proof}

For a reduced expression the word minors are the usual
\emph{unipotent minors}. Indeed,
$u\mapsto u\dot wP_J/P_J$ identifies
$U(w)=U^+\cap\dot wU^-\dot w^{-1}$ with $C_w$.
Conjugating the factors $u_{i_j}(z_j)$ by the preceding pinned
representatives gives the ordered root subgroup factorization
$g_{\le N}=u\dot w$ with $u\in U(w)$. For $v=w_{\le k}$ and $v'=v^{-1}w$, write
$g_{\le k}=u_k\dot v$ and the remaining product as
$u'\dot v'$, where $u'\in U^+$. Then
$u\dot v=u_k\dot v u'$, and $u'$ fixes the highest weight vector.
Consequently
\[ f_k=\Delta_{\Lambda_{i_k},w_{\le k}\Lambda_{i_k}}\big|_{U(w)}. \]
The valuation matrix on $X_w^{P_J}$ consists of the surviving
rows of $\nu$.

\begin{proposition}\label{prop:schubert-projection-clusters}
Let $J\subseteq K\subseteq I_0$ and $w\in W^K$, and let
$p\colon X_w^{P_J}\to X_w^{P_K}$ be the standard projection.
Construct the seeds $\Sigma_J,\Sigma_K$ from the same reduced
expression for $w$. Index the boundary variables $\tau_v$ on
$X_w^{P_J}$ by their Schubert divisors $X_v^{P_J}$, and let
\[ \mc{E}=\{v\in W^J\setminus W^K:v<w,\ \ell(v)=\ell(w)-1\}. \]
The map $q_p$ of Proposition~\ref{prop:cox-birational-specialization}
sets $\tau_v=1$ for $v\in\mc{E}$ and deletes the corresponding
columns of the exchange matrix. It sends each minimal lift to the
corresponding minimal lift on $X_w^{P_K}$, both initially and
after any common mutation sequence. In particular,
\[ \Up(\Sigma_K)\simeq\Up(\Sigma_J)/(\tau_v-1:v\in\mc{E}). \]
For $J\subseteq K\subseteq L$ and $w\in W^L$ the specializations
commute with composition.
\end{proposition}

\begin{proof}
Since $w\in W^K\subseteq W^J$, the projection identifies the two
open cells and is birational. The boundary primes of $X_w^{P_J}$
are the $X_v^{P_J}$ with $v\in W^J$, $v<w$ and
$\ell(v)=\ell(w)-1$. If $v^K$ is the minimal representative of
$vW_K$, the image of $X_v^{P_J}$ is $X_{v^K}^{P_K}$ and has
dimension $\ell(v^K)$. Thus the exceptional primes are exactly
those indexed by $\mc{E}$. Theorem~\ref{thm:cluster-contraction-descent}
gives the specialization of all cluster variables. The quotient
and composition formulas follow from
Proposition~\ref{prop:cox-birational-specialization} and
Theorem~\ref{thm:all-schubert-cox}.
\end{proof}

\subsection{The universal grading}

Let $S$ be the set of letters in $\mathbf i$ and
$Q_S=\bigoplus_{i\in S}\Z\alpha_i$ the root lattice on this support.
We assign the word minors the root degrees
\[ \lambda_k=\deg_{Q_S}f_k=\Lambda_{i_k}-w_{\le k}\Lambda_{i_k}. \]
Indeed, moving $t\in T$ through the factors of $g_{\le k}$ leaves
$w_{\le k}^{-1}(t)$ on the right. Thus
$f_k(t\cdot z)=t^{\lambda_k}f_k(z)$ even for a nonreduced prefix.
We give all canonical boundary sections root degree zero, so
$\deg_{Q_S}x_k=\lambda_k$ on every contraction. Under inverse
pullback the Cartan weight of $f_k$ is $-\lambda_k$. A choice of
linearization on a divisorial section space can shift these
weights by a character depending on the divisor class. We use
the shifted weights in the representation-theoretic statements.

\begin{proposition}\label{prop:universal-cox-cartan-grading}
Let $Y$ be as in Theorem~\ref{thm:all-schubert-cox}. Enumerate
its boundary primes as $D_1,\ldots,D_d$ and identify $\Cl(Y)$
with $\Z^d$ in this basis. Write $\nu_{ak}=-\ord_{D_a}(f_k)$ and
$\wtd{B}=(B\mid-B\nu^{\mathsf T})$. The homomorphism
$\mc{D}\colon\Z^{N+d}\to\Cl(Y)\oplus Q_S$ given by
\[ e_k\longmapsto(\nu_{\bullet k},\lambda_k),\qquad e_{N+a}\longmapsto([D_a],0) \]
fits into an exact sequence
\begin{equation}\label{eq:universal-cox-cartan-grading}
 0\longrightarrow\Z^{N-|S|}
 \xrightarrow{\ \wtd{B}^{\mathsf T}\ }
 \Z^{N+d}\xrightarrow{\ \mc{D}\ }
 \Cl(Y)\oplus Q_S\longrightarrow0.
\end{equation}
Thus the class and root degrees give the \emph{universal grading}
of the lifted seed. Every homogeneous grading by an abelian group
factors uniquely through $\mc{D}$.
\end{proposition}

\begin{proof}
Set $\lambda_{-\infty}=0$ and $i=i_k$. Since the reflections
between $p(k)$ and $k$ fix $\Lambda_i$, we have
$\lambda_k-\lambda_{p(k)}=w_{<k}\alpha_i$. The weight
$\alpha_i-\sum_j a_{ji}\Lambda_j$ is $W$-invariant. Applying
$1-w_{<k}$ to it and using the last occurrence of each letter
before $k$ gives
\[ \lambda_k+\lambda_{p(k)}+\sum_{j<k<s(j)}a_{i_j i}\lambda_j=\alpha_i. \]
In particular, $r_k$ and $r_{s(k)}$ have equal root degree, so
$\mc{D}\wtd{B}^{\mathsf T}=0$ by the formula for the
boundary columns. The same identity shows that the root degrees
generate $Q_S$. Since the boundary sections have degrees
$([D_a],0)$, the map $\mc{D}$ is surjective.

The unimodular minor on the successor columns shows that the
image of $\wtd{B}^{\mathsf T}$ is saturated of rank $N-|S|$.
This is the rank of $\ker\mc{D}$, so the lattices coincide,
proving
\eqref{eq:universal-cox-cartan-grading}. Its cokernel description
gives the universal property.
\end{proof}

In particular, the torus of diagonal rescalings compatible with
the exchanges is the product of the Cox grading torus and the
\emph{effective Cartan torus} $\Hom(Q_S,\C^\times)$. A birational
projection acts on the class grading by pushforward and on $Q_S$
by the identity.

\subsection{Changes of reduced expression}

To adapt the seed to different root operators we will change the
reduced expression for $w$. By Proposition~\ref{prop:minimal-lifting-mutation}
it suffices to compare the seeds on the open cell.

\begin{lemma}\label{lem:word-independence-cell}
The normalized unipotent-minor seeds of $\C[U(w)]$ associated
to all reduced expressions for $w$ belong to one mutation class.
\end{lemma}

\begin{proof}
We compare the seeds with the string coordinates of Shen and Weng
\cite[Sections~3.1 and~3.3]{ShenWeng}. For a reduced expression
$\mathbf i$, take the one-sided decorated double Bott--Samelson
cell with $\mathbf i$ on the upper side. Fix the initial opposite
decorations to be $(U^-,U^+)$. The successive positive decorations
$g_{\le k}U^+$ are compatible, since
$g_{<k}^{-1}g_{\le k}=u_{i_k}(z_k)\dot s_{i_k}\in
U^+\dot s_{i_k}U^+$. The final flag is opposite to $B^-$ exactly
when all terminal minors are nonzero
\cite[Theorem~2.7, Remark~2.8 and Definition~2.9]{ShenWeng}. Since
$g_{\le N}=u\dot w$, this condition defines the same dense open
subset of $U(w)$ for every reduced expression. The initial and
final decorations determine all intermediate ones for the chosen
word \cite[Lemma~2.11]{ShenWeng}.

By \cite[Definition~3.20]{ShenWeng}, the string coordinate just
after position $k$ on level $i_k$ is
$\Delta_{\Lambda_{i_k}}(g_{\le k})=f_k$. The leftmost string on
each level has coordinate one, including the extra Cartan levels
when $A$ is singular. These strings are frozen.
After deleting their columns the mutable rows give $-B$.
Indeed, consider the closed string from $k$ to $s(k)$ on level
$i=i_k$. With the convention for upper triangles in
\cite[Section~3.1]{ShenWeng}, its neighbors on that level
contribute $-1$ on the left and $1$ on the right, whenever
present. For $i_j\ne i$, the contributions in column $j$ sum to
\[ a_{i_j i}\bigl(\mathbf1_{j<s(k)<s(j)}-\mathbf1_{j<k<s(j)}\bigr). \]
Together these are the entries of $r_{s(k)}-r_k=-B_k$. Reversing
all signs preserves exchange binomials and commutes with mutation.

Shen and Weng realize each braid move by mutations and relabeling
of both the string matrix and its coordinates
\cite[Propositions~3.7 and~3.25]{ShenWeng}. Specializing the
leftmost strings to one gives the corresponding identities on
the common dense open subset, hence in $\C(U(w))$. Since braid
moves connect all reduced expressions, the assertion follows.
\end{proof}

\begin{corollary}\label{cor:canonical-cox-mutation-class}
For $Y=X_w^{P_J}$, the minimally lifted seeds associated to all
reduced expressions for $w$ belong to one mutation class. Each
sequence of cell mutations lifts uniquely to a sequence of Cox
ring mutations fixing the boundary sections.
\end{corollary}

\begin{proof}
Combine Lemma~\ref{lem:word-independence-cell} with
Proposition~\ref{prop:minimal-lifting-mutation}, using the equality
of Theorem~\ref{thm:all-schubert-cox}.
\end{proof}

We conclude with the descent of the group actions used in
Section~\ref{sec:roots}.

\begin{lemma}\label{lem:automatic-boundary-equivariance}
Let $p\colon X\to Y$ be a proper birational morphism of normal
projective varieties. Every action of a connected algebraic group
on $X$ descends uniquely to $Y$. In particular, the $B^+$-action
on $Z_{\mathbf i}$ descends along every such morphism.
\end{lemma}

\begin{proof}
Normality of $Y$ gives $p_*\OO_X=\OO_Y$, so the first assertion
is Blanchard's lemma \cite[Theorem~7.2.1]{BrionStructure}.
It yields a homomorphism $\Aut^0(X)\to\Aut^0(Y)$ making $p$
equivariant \cite[Corollary~7.2.2]{BrionStructure}. The action of
the Kac--Moody Borel on $Z_{\mathbf i}$ has image in the identity
component of its automorphism group, since $B^+$ is generated by
the torus and the positive root subgroups. The second assertion
follows by composition.
\end{proof}

\section{Simple-root operators}\label{sec:roots}

A seed with coordinates $\mathbf x=(x_j)_{j\in I}$ is
\emph{adapted} to a derivation $D$ if, on the fraction field,
\[ D=c\mathbf x^v\partial_b,\qquad c\in\C^\times,\qquad v\in\N^I,\qquad v_b=0, \]
where $b$ is frozen and $\partial_b$ denotes differentiation with
respect to $x_b$. We call $x_b$ the \emph{active coordinate}.
Thus $D$ kills all other coordinates, and its coefficient is a
monomial in them. We sometimes use a coordinate itself as an index,
writing, for example, $\partial_{x_b}$ and $B_{k,x_b}$.

Let $Y=X_w^{P_J}$ with $w\in W^J$, and let $R=\Cox(Y)$.
For each simple root $\alpha_i$ let $G_i\simeq\SL_2$ be the
subgroup generated by the two root subgroups for $\pm\alpha_i$.
By the Bruhat decomposition, $G_i$ preserves $Y$ precisely for
\[ i\in I_Y=\{i\in I_0:s_iwW_J\le wW_J\}. \]
We let the group act on functions by inverse pullback. Denote by
$E_i$ the operator on $R$ induced by the positive simple-root
subgroup, and for $i\in I_Y$ denote by $F_i$ and $H_i$ the operators
of the negative simple root and the coroot. We use the normalization
$[E_i,F_i]=H_i$ and $[H_i,E_i]=2E_i$. These actions preserve the
class grading. We describe the lifts to $R$ below.

Let $\supp(w)$ be the set of letters in a reduced expression of
$w$. For $i\in\supp(w)$ denote by $b_i$ the minimal lift of the
terminal minor $\Delta_{\Lambda_i,w\Lambda_i}|_{U(w)}$. At a
mutable position $k$ let $\delta_k=t_{i_k}$, using the numbers
$t_i$ of Section~\ref{sec:schubert}. Thus
$\delta_k B_{kl}=-\delta_l B_{lk}$ for mutable $k,l$.
The weight $\delta_k$ stays at position $k$ under mutation and
follows the position under relabeling.

\Needspace{20\baselineskip}
\begin{theorem}\label{thm:uniform-schubert-root-operators}
The operator $E_i$ is nonzero precisely for $i\in\supp(w)$.
For $i\in I_Y$ the same criterion holds for $F_i$.
Each of these nonzero operators $D$ admits an adapted seed in the
mutation class of Corollary~\ref{cor:canonical-cox-mutation-class}.
We can choose the seed so that, with exchange matrix $B^D$ and
active coordinate $b(D)$, we have
\[ D=c_D\prod_{x\ne b(D)}x^{m_x(D)}\partial_{b(D)},\qquad c_D\in\C^\times,\qquad m_x(D)\in\N. \]
For every mutable $k$, the exponent is
\[ m_{x_k}(D)=\sigma_D\frac{\delta_k}{t_i}B^D_{k,b(D)},\qquad \sigma_{E_i}=1,\quad\sigma_{F_i}=-1. \]
In particular the nonzero entries of the active column all have
sign $\sigma_D$.

The following choices have these properties.
\begin{enumerate}
\item For $E_i$, start with any reduced word for $w$ and mutate the
nonterminal occurrences of $i$ from left to right. The active
coordinate is $b_i$.
\item For $F_i$ with $s_iw<w$, start with a reduced word beginning
with $i$. In the initial seed $F_i=c_i x_1\partial_{\tau_1}$, where
$\tau_1$ is the canonical section of $X_{s_iw}^{P_J}$.
\item For $F_i$ with $s_iw>w$ and $i\in I_Y$, there is a unique
$j\in J$ such that $w^{-1}\alpha_i=\alpha_j$.
First pass to the seed for the reverse order of the word as in
Lemma~\ref{lem:reverse-cgl}. Then mutate the nonterminal occurrences
of $j$ in that order. The active coordinate is $b_j$.
\end{enumerate}
\end{theorem}

\subsection{A mutation criterion}

Let $\Sigma=(\mathbf x,B)$ be a full-rank seed, and let $R$ be a
complex algebra with $\cA(\Sigma)\subseteq R\subseteq\Up(\Sigma)$. Fix a positive skew-symmetrizer $(\delta_j)$ for its
principal part.

For a locally nilpotent derivation $D$ of $R$ and $0\ne f\in R$,
define the \emph{$D$-degree} of $f$ by
$\deg_D f=\max\{d:D^df\ne0\}$. This degree is additive on products
by the Leibniz rule in characteristic zero.

Consider distinct positions $a_1,\ldots,a_r=b$, with $a_p$
mutable for $p<r$ and $b$ frozen. We call them an \emph{oriented
chain} of sign $\varepsilon\in\{1,-1\}$ if
\[ B_{a_p,a_q}=\varepsilon\bigl(\mathbf1_{q=p-1}-\mathbf1_{q=p+1}\bigr)\qquad(1\le p<r,\ 1\le q\le r), \]
We allow $r=1$.

\begin{proposition}\label{prop:derivation-chain}
Let $D$ be a locally nilpotent derivation of $R$.
Suppose that the coordinates of an oriented chain
$a_1,\ldots,a_r=b$ have $D$-degree one and all other initial
coordinates lie in $\ker D$. If $Dx_{a_1}$ is a nonzero scalar
multiple of a Laurent monomial in the invariant coordinates,
mutation at $a_1,\ldots,a_{r-1}$ in that order gives a seed
adapted to $D$.

Let $h$ be the indicator vector of the chain, and let $m^{(0)}$
be the exponent vector of $Dx_{a_1}$. Suppose also that
$\delta_{a_p}=t$ for $p<r$, where $t>0$, and that
\begin{equation}\label{eq:initial-derivation-column}
 m_j^{(0)}=\varepsilon\frac{\delta_j}{t}(Bh)_j+\mathbf1_{j=a_1}
 \qquad(j\text{ mutable}).
\end{equation}
In the resulting seed, with exchange matrix $B^{\mathrm{fin}}$,
the mutable exponents of $Dx_b$ are
\[ m_j=\varepsilon\frac{\delta_j}{t}B^{\mathrm{fin}}_{j,b}\qquad(j\text{ mutable}). \]
\end{proposition}

\begin{proof}
If $r=1$, the only moving coordinate is already frozen.
Lemma~\ref{lem:cluster-coordinate-primality} gives nonnegative
exponents, and the column formula is \eqref{eq:initial-derivation-column}.
Suppose $r\ge2$. Let $a$ and $s$ be the first two positions of
the remaining chain.
Of the later positions, only $s$ is joined to $a$, with
$B_{a,s}=-\varepsilon$. Mutation at $a$ therefore leaves the
submatrix on the later positions unchanged. The exchange has the form
$x_ax_a'=M+x_s C$,
where $M$ and $C$ are monomials in invariant coordinates.
The right side has $D$-degree one, since its derivative is
$C Dx_s\ne0$ and its second derivative vanishes. As $x_a'\in R$
and $\deg_D x_a=1$, additivity gives $Dx_a'=0$. Differentiating
the exchange now gives
\begin{equation}\label{eq:chain-derivative-recurrence}
 Dx_s=\frac{x_a'}{C}Dx_a.
\end{equation}
By induction, only $x_b$ moves in the final seed and $Dx_b$
is a scalar multiple of a Laurent monomial in the other
coordinates. Since $Dx_b\in R$, its exponents are nonnegative by
Lemma~\ref{lem:cluster-coordinate-primality}.

At each step let $B$ be the current matrix, $h$ the indicator of
the remaining chain, $a$ its first position, and $m$ the exponent
vector of $Dx_a$. We show that
\begin{equation}\label{eq:intermediate-derivation-column}
 m_j=\varepsilon\frac{\delta_j}{t}(Bh)_j+\mathbf1_{j=a}
 \qquad(j\text{ mutable}).
\end{equation}
Initially this is \eqref{eq:initial-derivation-column}. After
mutation at $a$ we have $h'=h-e_a$. Since only $s$ contributes
to row $a$ among the later positions, matrix mutation gives
\[ (B'h')_j=(Bh)_j-\varepsilon[\varepsilon B_{j,a}]_+\quad(j\ne a),\qquad (B'h')_a=\varepsilon. \]
On the other hand, \eqref{eq:chain-derivative-recurrence} gives
\[ m_j'=m_j-[-\varepsilon B_{a,j}]_++\mathbf1_{j=s}\quad(j\ne a),\qquad m_a'=1. \]
Indeed, the term $\mathbf1_{j=s}$ removes the factor $x_s$
from the exchange monomial $x_sC$ when computing the exponent
in $C$. Using $\delta_jB_{j,a}=-t B_{a,j}$, we obtain
\eqref{eq:intermediate-derivation-column} with $s$ in place of
$a$. At the last step $h=e_b$, and the indicator vanishes at
every mutable position.
\end{proof}

\subsection{Equivariant compactifications}

Let $Y$ be a normal projective variety with an action of the
additive group $\mb{G}_a$. Let $C\subseteq Y$ be an invariant
factorial affine open subset with $\C[C]^\times=\C^\times$.
Write $D_1,\ldots,D_d$ for the boundary prime divisors,
$\tau_a$ for their canonical sections, and
$\nu_a(f)=-\ord_{D_a}(f)$. Let $D$ be the infinitesimal action
on $\C[C]$. Suppose that the minimal lift $\wtd{\Sigma}$
of a seed $\Sigma$ on $C$ has full row rank and satisfies
$\Cox(Y)=\Up(\wtd{\Sigma})$.

\begin{proposition}\label{prop:equivariant-adaptation}
The action lifts to $\Cox(Y)$, fixing the $\tau_a$. The induced
derivation $\wtd{D}$ preserves the class grading and satisfies
\begin{equation}\label{eq:equivariant-minimal-derivative}
 \wtd{D}(\wtd{f})=
 \bs{\tau}^{\nu(f)-\nu(Df)}\wtd{Df},
 \qquad \nu(f)-\nu(Df)\in\N^d
 \qquad(Df\ne0).
\end{equation}
For every $0\ne f\in\C[C]$ we have
$\deg_{\wtd{D}}\wtd{f}=\deg_D f$.

Suppose that a mutation sequence on $C$ gives coordinates
$(g_j)$ in which $D=c\prod_{j\ne b}g_j^{m_j}\partial_{g_b}$,
with $b$ frozen, $c\in\C^\times$, and $m_j\in\Z$.
The same mutations give an adapted Cox seed with coordinates
$x'_j=\wtd{g_j}$ and $\tau_a$. In these coordinates
\[ \wtd{D}=c\bs{\tau}^{\nu(g_b)-\sum_{j\ne b}m_j\nu(g_j)}\prod_{j\ne b}(x'_j)^{m_j}\partial_{x'_b}, \]
and all exponents are nonnegative. This construction commutes with
equivariant projective birational contractions preserving $C$
and satisfying the same hypotheses.
\end{proposition}

\begin{proof}
Connectedness of $\mb{G}_a$ implies that each $D_a$ is invariant.
The infinitesimal action thus preserves the discrete valuation ring
at its generic point and the maximal ideal of that ring. By the
Leibniz rule it preserves every integral power of this ideal in the
fraction field, so $\ord_{D_a}(Df)\ge\ord_{D_a}(f)$.

It follows from the valuation description of the Cox ring that
$\wtd{D}(f\bs{\tau}^u)=(Df)\bs{\tau}^u$ defines
a derivation of degree zero. It is locally nilpotent since $D$ is,
and exponentiation gives the lifted action. Taking $u=\nu(f)$
proves \eqref{eq:equivariant-minimal-derivative}. Every iterate
differentiates only $f$, which proves the degree assertion.

By Proposition~\ref{prop:minimal-lifting-mutation}, the mutated
coordinates are the minimal lifts of the $g_j$ together with
the $\tau_a$. Applying \eqref{eq:equivariant-minimal-derivative}
to $g_b$ and using additivity of $\nu$ on products gives the
formula for $\wtd{D}$. Its coefficient belongs to $\Cox(Y)$
because it is $\wtd{D}(x'_b)$. Hence its exponents are
nonnegative by Lemma~\ref{lem:cluster-coordinate-primality}.

Under a contraction the exceptional sections specialize to one
by Proposition~\ref{prop:cox-birational-specialization}. These
sections are invariant. Hence both operations commute with specialization.
\end{proof}

In particular, lifting preserves the $D$-degrees and the entries
of the exchange matrix along the chain in
Proposition~\ref{prop:derivation-chain}. The derivative of the
first coordinate acquires only a monomial in the boundary sections.
The mutable exponents in the adapted seed are therefore unchanged.

There is also a geometric way to check the hypotheses on the chain.
The $D$-degree of a function is its degree along a general orbit,
parametrized by $\mb{G}_a$. A function of degree one vanishes
at a single simple point on such an orbit. If a principal prime
divisor is invariant, its defining equation is invariant as well,
since the only units are constants and $\mb{G}_a$ has no
nontrivial characters. Thus when the zero divisor of the first
derivative is supported on invariant prime coordinate divisors,
factoriality gives the required monomial expression.

\begin{remark}
On $\Cox(\mb{P}^2)=\C[x,y,z]$ consider the seed with all three
coordinates frozen. The homogeneous locally nilpotent derivation
$D=x\partial_y+y\partial_z$ satisfies $D^2z=x\ne0$. An adapted seed
would give every coordinate degree at most one, and here there
are no mutations. Thus even a homogeneous additive group action
need not admit an adapted seed.
\end{remark}

\subsection{Positive simple roots}

Let $Y$ be $Z_{\mathbf i}$ or one of its contractions in
Theorem~\ref{thm:all-schubert-cox}, where
$\mathbf i=(i_1,\ldots,i_N)$ is any word. For each contracted
boundary divisor $D_k$ we set $\tau_k=1$. For each letter $i$
of the word, denote by $b_i$ the lift of its terminal minor.

\begin{proposition}\label{prop:direct-positive-operators}
The positive simple-root operator $E_i$ on $\Cox(Y)$ is locally
nilpotent and preserves the class grading. It is nonzero precisely
when $i$ occurs in $\mathbf i$. In that case, mutating the
nonterminal occurrences of $i$ from left to right gives a seed
adapted to $E_i$, with active coordinate $b_i$. If $B^i$ is
the resulting exchange matrix, then
\[ E_i=c_i\prod_{z\ne b_i}z^{m_z(i)}\partial_{b_i},\qquad m_{x_k}(i)=\frac{\delta_k}{t_i}B^i_{k,b_i}\quad(k\text{ mutable}), \]
where $c_i\in\C^\times$ and $m_z(i)\in\N$. The operators and
adapted seeds commute with further contractions preserving the
affine chart.
\end{proposition}

\begin{proof}
The Borel action preserves the affine chart and descends to $Y$
by Lemma~\ref{lem:automatic-boundary-equivariance}. Apply
Proposition~\ref{prop:equivariant-adaptation} to the positive
simple-root subgroup. This gives local nilpotence, homogeneity,
and compatibility with contractions. It remains to construct
the adapted seed on $Z_{\mathbf i}$.

For each $j$ let $v_j$ be a highest-weight vector in the
integrable module $V(\Lambda_j)$, and let $\xi_j$ be the
functional extracting its coefficient. With $e_i$ the positive
Chevalley generator, $\xi_j e_i=0$ for $j\ne i$, whereas
$\xi_i e_i\ne0$ and $\xi_i e_i^2=0$. Indeed, the simple
$i$-string through $\Lambda_j$ has length
$\innerprod{\Lambda_j,\alpha_i^\vee}=\mathbf1_{i=j}$.
The lifted prefix minor $x_k$ is the section defined by
$\xi_{i_k}$. Its natural linearization for the root subgroup
agrees with the lift above, since $\mb{G}_a$ has no
nontrivial characters. If $i_k=i$, the derivative section is
nonzero at a point of the prefix mapping to $s_iB^+$, obtained
by fixing all factors except the $k$-th at the identity.
Thus the coordinates of $E_i$-degree one are precisely the
$x_k$ with $i_k=i$. All others are invariant, including the
boundary sections. This also proves the nonvanishing criterion.

Let $a$ be the first occurrence of $i$ and write $g=g_{<a}$.
Since $g$ fixes $v_i$, the first column of $A_i(g)$ is
$(1,0)^{\mathsf T}$. Now $q_i(z_a)v_i=z_av_i+\dot s_i v_i$,
so $E_if_a$ is a nonzero scalar multiple of the lower right entry
of $A_i(g)$, which equals $\det A_i(g)$. For $j\ne i$ the minor
$\Delta_{\Lambda_j}(g)$ equals $f_k$ at the last occurrence $k<a$
of $j$, or one if $j$ is absent. Equation~\eqref{eq:word-determinant}
therefore gives
\[ E_if_a=c_i\prod_{k<a<s(k)}f_k^{-a_{i_k i}}. \]
At this first occurrence the degree relation in the proof of
Lemma~\ref{lem:arbitrary-word-degrees} reads
$d_a=[D_a]-\sum_{k<a<s(k)}a_{i_k i}d_k$. Homogeneity therefore gives
\begin{equation}\label{eq:direct-first-derivative}
 E_ix_a=c_i\tau_a\prod_{k<a<s(k)}x_k^{-a_{i_k i}}.
\end{equation}

The occurrences of $i$ form an oriented chain of sign $1$,
ending at $b_i$. Let $h$ be their indicator, extended by zero
on the boundary coordinates. To verify
\eqref{eq:initial-derivation-column}, use
$B_k=(L_{\mathbf i})_k-(L_{\mathbf i})_{s(k)}$ on the cell.
If $i_k=i$, then $(L_{\mathbf i}h)_k=1+\mathbf1_{k>a}$,
where we restrict $h$ to the word positions.
If $i_k\ne i$, then $(L_{\mathbf i}h)_k=a_{i,i_k}\mathbf1_{k>a}$.
Thus at a mutable position $k$ we have
\[ (Bh)_k=-\mathbf1_{k=a}-a_{i,i_k}\mathbf1_{k<a<s(k)}. \]
Together with $t_{i_k}a_{i,i_k}=t_i a_{i_k,i}$, this recovers
the mutable exponents in \eqref{eq:direct-first-derivative}.
Proposition~\ref{prop:derivation-chain} now gives the assertion.
\end{proof}

\subsection{Negative roots on Bott--Samelson varieties}

Left multiplication on the first factor of $Z_{\mathbf i}$ gives
a negative simple-root operator in the initial seed.

\begin{proposition}\label{prop:first-factor-negative}
Let $\mathbf i=(i_1,\ldots,i_N)$ be nonempty, and let
$p:Z_{\mathbf i}\to Y$ be as in Theorem~\ref{thm:all-schubert-cox}.
The first boundary divisor $D_1$ survives the contraction.
The action of $G_{i_1}$ descends to $Y$ and its Cox ring.
In the initial lifted seed,
\[ F_{i_1}=c\,x_1\partial_{\tau_1},\qquad c\in\C^\times, \]
where $\tau_1$ is the canonical section of $p(D_1)$. The only
possible nonzero entry in the $\tau_1$-column is $-1$ in row one,
when that position is mutable. Thus the mutable exponents are
$m_{x_k}=-\delta_k B_{k,\tau_1}/t_{i_1}$. These formulas commute
with further contractions preserving the affine chart.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:automatic-boundary-equivariance}, the action of
$G_{i_1}$ descends to $Y$. Connectedness implies that $G_{i_1}$
preserves each exceptional prime of $p$. Under the equivariant
projection $m_1:Z_{\mathbf i}\to P_{i_1}/B^+\simeq\mb{P}^1$,
the divisor $D_1$ is the fiber over the base flag. The group moves
this flag and hence moves $D_1$, so $D_1$ survives.

Give $\OO(D_1)=m_1^*\OO_{\mb{P}^1}(1)$ its natural
linearization. For $k>1$ the group preserves $D_k$, and we use the
divisor linearization fixing $\tau_k$. These line bundles form
a Picard basis and hence define a graded action on
$\Cox(Z_{\mathbf i})$. Since $G_{i_1}$ has no nontrivial
characters, the induced linearization on every prefix line bundle
agrees with its natural one. The negative root operator annihilates
the highest coordinate functional, so $F_{i_1}x_k=0$ for every
$k$. On the first $\mb{P}^1$ the two coordinate sections
satisfy $F_{i_1}\tau_1=cx_1$ with $c\ne0$. This determines the
derivation since the seed coordinates generate the fraction field.

Every exceptional prime is a boundary divisor $D_k$ with $k>1$.
Its canonical section is fixed by $G_{i_1}$, so specialization
at one descends the graded action to $\Cox(Y)$, compatibly with
further contractions. The assertion about the $\tau_1$-column
follows from \eqref{eq:arbitrary-word-boundary-exchange}. Since
$\delta_1=t_{i_1}$ when the first position is mutable, this also
gives the exponent formula.
\end{proof}

For reduced expressions in finite type, Chary, Kannan, and
Parameswaran obtained the orthogonality condition below in their
description of the root spaces of global vector fields
\cite[Proposition~6.3]{CKPAutomorphisms}. The following argument
applies to arbitrary words in symmetrizable Kac--Moody type.

\begin{proposition}\label{prop:negative-extension-bott-samelson}
Let $a$ be the first occurrence of $i$ in $\mathbf i$.
The canonical action of $B_i=G_i\cap B^+$ on $Z_{\mathbf i}$
extends to $G_i$ if and only if $a_{i,i_k}=0$ for every $k<a$.
Equivalently, commuting adjacent orthogonal letters can move this
occurrence of $i$ to the beginning of the word.

In this case the action descends along every contraction in
Theorem~\ref{thm:all-schubert-cox}, the divisor $D_a$ survives,
and $F_i=c_i x_a\partial_{\tau_a}$ in the initial lifted seed
for some $c_i\in\C^\times$.
\end{proposition}

\begin{proof}
Suppose the action extends to $G_i$. Each prefix projection
$\pi_k:Z_{\mathbf i}\to Z_{(i_1,\ldots,i_k)}$ is an iterated
$\mb{P}^1$-bundle, so $(\pi_k)_*\OO_{Z_{\mathbf i}}$ is
the structure sheaf of the prefix variety. By Blanchard's lemma
the action descends uniquely to each prefix, making $\pi_k$
equivariant \cite[Theorem~7.2.1]{BrionStructure}.

For $k<a$ the prefix contains no $i$, so its positive simple-root
operator $E_i$ vanishes by
Proposition~\ref{prop:direct-positive-operators}.
The relation $[E_i,F_i]=H_i$ forces the coroot torus to act
trivially. Yet on the curve $P_{i_k}/B^+$ obtained by varying
only the $k$-th factor, the torus acts on the affine parameter
with weight $a_{i,i_k}$. Thus $a_{i,i_k}=0$ for all $k<a$.

Conversely, orthogonality allows us to move this letter to the
front. Indeed, for two orthogonal simple roots the corresponding
rank-two flag variety is a product of two projective lines.
Interchanging the two steps of the gallery gives a
$B^+$-equivariant isomorphism, interchanging the boundary sections
and the associated prefix minors, since each reflection fixes the
other fundamental weight. After these interchanges, left
multiplication on the first factor extends the $B_i$-action.
Proposition~\ref{prop:first-factor-negative} gives the remaining
claims.
\end{proof}

\begin{corollary}\label{cor:schubert-left-descent-direct}
Suppose $w\in W^J$ and $s_iw<w$. For a reduced word beginning
with $i$, the initial lifted seed of $\Cox(X_w^{P_J})$ is
adapted to $F_i$, with active coordinate the canonical section
of $X_{s_iw}^{P_J}$ and coefficient a nonzero scalar multiple
of the first lifted minor.
\end{corollary}

\begin{proof}
A right descent of $s_iw$ in $J$ would also be a right descent
of $w$, since prepending $i$ to a reduced expression of $s_iw$
gives a reduced expression of $w$. Hence $s_iw\in W^J$, and the
Bott--Samelson map sends $D_1$ onto the Schubert divisor
$X_{s_iw}^{P_J}$. Apply Proposition~\ref{prop:first-factor-negative}.
\end{proof}

\subsection{Stabilizing negative simple roots}

Return to $Y=X_w^{P_J}$. For $i\in I_Y$ the action of $G_i$
lifts uniquely to the graded Cox ring. Indeed, $G_i\simeq\SL_2$
has trivial character group and Picard group, so the forgetful map
from the equivariant divisor class group to $\Cl(Y)$ is an
isomorphism \cite[(1) and Remark~2.2.2]{Vezier}. We linearize the
divisorial sheaves of the boundary basis and extend to all classes
by reflexive tensor products and duals. The resulting action on
$R$ agrees on the positive root subgroup with the one constructed
above, since $\mb{G}_a$ has no nontrivial characters.

Corollary~\ref{cor:schubert-left-descent-direct} treats the left
descents. For the remaining stabilizing indices, we transfer the
negative operator to a positive operator on the cell for $w^{-1}$.
The reverse order on $U(w)$ and the word order on $U(w^{-1})$
give the same minors up to normalization, and their exchange
matrices have opposite signs.

An \emph{interval order} on the positions of a word is an ordering
in which every initial segment is an interval of the original word.
The initial order and its reverse are examples. We use the seeds
associated to these orders by Goodearl and Yakimov
\cite[Sections~3 and~7]{GYIntegral}.

\begin{lemma}\label{lem:reverse-cgl}
Let $\mathbf i=(i_1,\ldots,i_N)$ be a reduced expression of $w$,
and write $\mathbf i^{\mathrm{op}}=(i_N,\ldots,i_1)$.
The seed for the reverse order on $U(w)$ is reachable from the
word seed. At position $r$ in this order, with $k=N+1-r$,
its coordinate is, up to a nonzero scalar,
\[ g_r=\Delta_{w_{<k}\Lambda_{i_k},\,w\Lambda_{i_k}}|_{U(w)}. \]
Its extended exchange matrix and mutable symmetrizer are
\begin{equation}\label{eq:reverse-matrix-sign}
 B^{\mathrm{rev}}=-B_{\mathbf i^{\mathrm{op}}},\qquad
 \delta_r=t_{i_{N+1-r}}.
\end{equation}
The terminal coordinates are the original terminal minors indexed
by the same letters. If $n\mapsto n^T$ denotes the Chevalley
antiautomorphism interchanging opposite pinned root subgroups,
the isomorphism of varieties
\[ \iota_w:U(w)\longrightarrow U(w^{-1}),\qquad n\longmapsto\dot w^{-1}n^T\dot w \]
pulls the word minors for $\mathbf i^{\mathrm{op}}$ back to the
$g_r$, up to nonzero scalars.
\end{lemma}

\begin{proof}
We use the integral quantum seeds of
\cite[Theorems~3.11(c), 4.8(b), and~7.3]{GYIntegral}.
The transpose of the matrix in \cite[Proposition~7.2]{GYIntegral}
is our word matrix. By \cite[(6.8) and Theorem~7.1(a)]{GYIntegral},
at $q^{1/2}=1$ the initial minors specialize to matrix coefficients
of extremal vectors. More precisely, the extremal vector of weight
$v\lambda$ in \cite[Section~6.2]{GYIntegral} is
$T_{v^{-1}}^{-1}v_\lambda$, where the $T_i$ are the braid operators.
At $q=1$ each $T_i^{-1}$ acts by a representative of $s_i$ in the
rank-one subgroup. We choose the pinning so that these are the
representatives $\dot s_i$. This identifies the initial coordinates
with the word minors. Any other choice of simple root parameters
is obtained by torus conjugation, since the simple roots are
independent. Each word minor then scales by a character evaluated
on its root degree. Proposition~\ref{prop:universal-cox-cartan-grading}
shows that the two monomials of every exchange scale alike.

The integral exchanges specialize to ordinary mutations. To reach
the reverse order, take the successive orders
$(l,l-1,\ldots,1,l+1,\ldots,N)$ for $l=1,\ldots,N$, moving $l+1$
to the front by adjacent interchanges when $l<N$.
For an interchange of distinct letters we permute the two seed
positions. For equal letters we mutate at the earlier position.
We index the resulting variables by their intervals as in
\cite[Equation~(3.33)]{GYIntegral}.

Let $a(k)$ denote the last occurrence of $i_k$. In the reverse
order the variable at $r$ is the normalized prime associated to
the interval $[k,a(k)]$.
By \cite[Theorem~7.1(c)]{GYIntegral}, its specialization is the
minor with weights $w_{<k}\Lambda_{i_k}$ and
$w_{\le a(k)}\Lambda_{i_k}$. For a singleton interval the same
formula follows by translating the one-letter minor by $w_{<k}$
as in \cite[Lemma~7.6]{GYIntegral}.
All later reflections fix $\Lambda_{i_k}$, so the latter weight
is $w\Lambda_{i_k}$. The position is terminal in the reverse order
exactly when $k$ is the first occurrence of $i_k$. Then
$w_{<k}\Lambda_{i_k}=\Lambda_{i_k}$, and the frozen coordinate
is unchanged.

To see the sign in \eqref{eq:reverse-matrix-sign}, compare the
two quantum seeds before specialization. Write
$\beta_k=w_{<k}\alpha_{i_k}$ and $k_r=N+1-r$. The root sequence
of the inverse word is $\beta_r^{\mathrm{op}}=-w^{-1}\beta_{k_r}$.
Choose the invariant form in the normalization of
\cite[Section~5]{GYIntegral}. The elementary commutation parameters
are $\nu_{kl}=q^{(\beta_k,\beta_l)/2}$ for $k>l$,
$\nu_{lk}=\nu_{kl}^{-1}$, and $\nu_{kk}=1$.
Weyl invariance preserves the pairings and reversal interchanges
the order, so $\nu_{k_r,k_s}=(\nu^{\mathrm{op}}_{rs})^{-1}$.
The commutation parameter for two seed coordinates is the product
of these parameters over the two sets of occurrences of their
respective letters in the corresponding initial segments
\cite[Equation~(3.32)]{GYIntegral}. Thus the commutation matrices
of the two seeds are entrywise inverses. The weight maps also have
the same kernel, since the corresponding weights satisfy
\[ w_{<k}\Lambda_{i_k}-w\Lambda_{i_k}=-w\bigl(\Lambda_{i_k}-w^{-1}w_{<k}\Lambda_{i_k}\bigr). \]

By \cite[Theorem~3.11(a)]{GYIntegral}, each exchange vector is
uniquely determined by weight zero and its prescribed commutation
pairings with the seed coordinates. In both orders the off-diagonal
pairings are one, and the square of the diagonal pairing in row $r$
is $q_{i_{k_r}}^{-2}$, where $q_i=q^{(\alpha_i,\alpha_i)/2}$
\cite[Equations~(3.34) and~(7.4)]{GYIntegral}.
Negating an exchange vector for the inverse word compensates
for inversion of the commutation matrix, without changing its
zero weight. Uniqueness proves the matrix identity, including
the frozen columns. The interchanges carry the symmetrizer
weights with their letters.

Finally, Chevalley transposition sends the root subgroup for
$\beta$ to the one for $-\beta$, so conjugation by $\dot w^{-1}$
after transposition gives an anti-isomorphism
$U(w)\to U(w^{-1})$. The inverse-word prefix ending at $r$
is $w^{-1}w_{<k}$. In the contravariant form of the
highest-weight module, $\dot w^T=\dot w^{-1}$. With
$\lambda=\Lambda_{i_k}$ and extremal vectors denoted by $v_\mu$,
we therefore have, up to their normalization,
\[ (v_\lambda,\dot w^{-1}n^T\dot w\,v_{w^{-1}w_{<k}\lambda})=(v_{w_{<k}\lambda},n v_{w\lambda}). \]
This gives the claimed pullback.
\end{proof}

\begin{proposition}\label{prop:non-descent-negative}
Suppose $i\in I_Y$ and $w<s_iw$. Then
$w^{-1}\alpha_i=\alpha_j$ for a unique $j\in J$.
The operator $F_i$ is nonzero precisely when $j\in\supp(w)$.
In that case, passing to the reverse order and then mutating the
nonterminal occurrences of $j$ gives an adapted seed for $F_i$.
Its active coordinate is $b_j$, and its mutable exponents are
$m_{x_k}(F_i)=-\delta_k B^{F_i}_{k,b_j}/t_i$.
\end{proposition}

\begin{proof}
The projection to $W/W_J$ preserves Bruhat order, so
$s_iwW_J=wW_J$. As $w\in W^J$, length is additive in
$w(w^{-1}s_iw)$, and the second factor is an element of $W_J$
of length one. Thus $w^{-1}s_iw=s_j$ for a unique $j\in J$.
The root $w^{-1}\alpha_i$ is positive, whence
$w^{-1}\alpha_i=\alpha_j$. Weyl invariance gives $t_i=t_j$.

We next show that $G_i$ normalizes $U(w)$. Let $R_i^+$ and $R_j^-$
be the kernels of the standard Levi projections of the minimal
parabolics for $i$ and $j$ containing $B^+$ and $B^-$, respectively.
We claim that
\[ U(w)=R_i^+\cap\dot w R_j^-\dot w^{-1}. \]
Indeed, the root subgroups in the factorization of $U(w)$ correspond
to positive roots $\beta$ with $w^{-1}\beta<0$. None has
$\beta=\alpha_i$, and none has $w^{-1}\beta=-\alpha_j$, since
$w\alpha_j=\alpha_i$. Thus every factor lies in both groups on the
right by the standard Levi decompositions \cite{Kumar}. The reverse
inclusion follows from $R_i^+\subseteq U^+$ and $R_j^-\subseteq U^-$.
Both groups in the intersection are normalized by $G_i$, since
$\dot w^{-1}G_i\dot w=G_j$.

As $\dot w^{-1}G_i\dot w=G_j\subset P_J$, the group $G_i$ fixes
$wP_J$ and acts on the open cell $U(w)wP_J$ by conjugation.
It preserves each boundary prime by connectedness. The divisor
linearizations fix the $\tau_a$, so $F_i$ acts on the coefficients
in the valuation description of the Cox ring.

For a constant $c_w\in\C^\times$ determined by the pinning we have
\[ \iota_w\bigl(u_{-i}(z)n u_{-i}(-z)\bigr)=u_j(-c_wz)\iota_w(n)u_j(c_wz). \]
The same argument with $w^{-1}$ in place of $w$ shows that $G_j$
normalizes $U(w^{-1})$. Moreover,
$w\alpha_j=\alpha_i>0$, so $u_j(z)$ fixes the flag $w^{-1}B^+$.
Its left action on the cell $U(w^{-1})w^{-1}B^+$ is consequently
conjugation. With inverse pullback on functions, $\iota_w$ thus
identifies $F_i$ on the open cell with a nonzero scalar multiple
of $E_j$ on the inverse cell.

Lift the mutations of Lemma~\ref{lem:reverse-cgl} to $R$.
Proposition~\ref{prop:minimal-lifting-mutation} gives the minimal
lifts of the reverse coordinates, and
\eqref{eq:equivariant-minimal-derivative} identifies their
$F_i$-degrees with the $E_j$-degrees of the inverse-word minors.
Thus $F_i=0$ if $j$ is absent. Otherwise precisely the
$j$-positions have degree one. At the first such position the
cell derivative is, up to a nonzero scalar, the monomial computed
in the proof of Proposition~\ref{prop:direct-positive-operators}
for the inverse word. Minimal lifting introduces only a monomial
in the invariant boundary sections.

By \eqref{eq:reverse-matrix-sign}, both the cell matrix and
the chain sign are negated relative to the inverse word.
Thus the product $\varepsilon B$ in
\eqref{eq:initial-derivation-column} is unchanged on cell
coordinates. The boundary columns do not contribute to $Bh$
because the chain indicator vanishes there.
Proposition~\ref{prop:derivation-chain} applies with
$\varepsilon=-1$ and $t=t_j=t_i$, giving the asserted exponents.
The active coordinate $b_j$ is the original lifted terminal
minor by Lemma~\ref{lem:reverse-cgl}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform-schubert-root-operators}]
Proposition~\ref{prop:direct-positive-operators} treats $E_i$.
For $F_i$, Corollary~\ref{cor:schubert-left-descent-direct}
handles the left descents and Proposition~\ref{prop:non-descent-negative}
the other stabilizing indices. Corollary~\ref{cor:canonical-cox-mutation-class}
ensures that all three constructions take place in one mutation class.

For $i\in I_Y$, vanishing of either $E_i$ or $F_i$ gives
$H_i=[E_i,F_i]=0$. Then $[H_i,E_i]=2E_i$ and $[H_i,F_i]=-2F_i$
force both operators to vanish. Hence the support criterion for
$F_i$ follows from the one for $E_i$.
\end{proof}

\subsection{Maximal derivatives of cluster monomials}

A \emph{cluster monomial} is a monomial with nonnegative exponents
in the coordinates of a single reachable seed, including the frozen
coordinates. We next show that the last nonzero derivative of such
a monomial is again a cluster monomial up to a scalar.

\begin{proposition}\label{prop:maximal-root-derivative}
Let $R$ be a complex upper cluster algebra with polynomial frozen
variables and a full-row-rank exchange matrix. Suppose a reachable
seed is adapted to a locally nilpotent derivation $D=M\partial_b$,
where $b$ denotes the active coordinate. Assume that all nonzero
entries of the $b$-column have the same sign and that the column
is nonzero at every mutable position whose variable divides $M$.
For every cluster monomial $z$ of $D$-degree $d$, the maximal
divided derivative $D^dz/d!$ is a nonzero scalar multiple of a
cluster monomial.
\end{proposition}

\begin{proof}
Negating the matrix preserves the exchange relations, so we may
assume $B_{k,b}\le0$ for all mutable $k$. Let
$J=\{k:B_{k,b}<0\}$. By the separation formula
\cite[Theorem~2.5]{Qin} we have $z=x^g F(y)$, where $g$ is the
pointed exponent, $F$ is a polynomial with constant term one,
and $y_k=\prod_j x_j^{B_{k,j}}$. The exponent of $b$ in $y_k$
is negative for $k\in J$ and zero otherwise. Full row rank keeps
distinct monomials of $F$ distinct after substitution. Thus the
highest exponent of $b$ in $z$ is $g_b$. The terms of this degree
sum to
\[ z^{\mathrm{top}}=x^g\bigl(F(y)\big|_{y_k=0\ (k\in J)}\bigr), \]
where we set the indicated formal variables to zero before
substituting the Laurent monomials for the others.
Since $M$ is independent of $b$, we have $d=g_b$.

By Qin's freezing theorem \cite[Theorem~5.11]{Qin},
$z^{\mathrm{top}}$ is a localized cluster monomial after freezing
$J$, that is, a cluster monomial times a Laurent monomial in the
frozen coordinates of the new seed. The corresponding mutations
in the original pattern avoid $J$ and hence fix every factor of
$M$. They also fix $b$. It follows that
\[ \frac{D^dz}{d!}=M^d b^{-d}z^{\mathrm{top}} \]
is a scalar multiple of a Laurent monomial in a reachable seed.
It belongs to $R$, so Lemma~\ref{lem:cluster-coordinate-primality}
gives nonnegative exponents.
\end{proof}

\begin{corollary}\label{cor:schubert-maximal-root-derivatives}
Let $D$ be a nonzero operator in
Theorem~\ref{thm:uniform-schubert-root-operators}.
For a cluster monomial $z$ of $D$-degree $d$, the element
$D^dz/d!$ is a nonzero scalar multiple of a cluster monomial
in the same mutation class.
\end{corollary}

\begin{proof}
By the exponent formula in the theorem, all nonzero entries of
the active column have the same sign, and its support consists
precisely of the mutable positions whose variables divide the
coefficient of $D$. Apply Proposition~\ref{prop:maximal-root-derivative}.
\end{proof}

\begin{corollary}\label{cor:extremal-cluster-variables}
Let $L$ be a standard Levi subgroup of finite type preserving $Y$
and acting on $R$ through a lift of this action. Let $V\subset R$
be a simple finite-dimensional $L$-module. If one extremal vector
of $V$ is a scalar multiple of a cluster monomial, so is every
extremal vector. The same holds for a single seed coordinate,
mutable or frozen.
\end{corollary}

\begin{proof}
Extremal weight lines are connected by simple reflections.
On such a line a reflection that changes the weight acts, up
to a scalar, by the maximal nonzero power of the corresponding
raising or lowering operator. This follows from the rank-one
weight string through that extremal weight. Apply
Corollary~\ref{cor:schubert-maximal-root-derivatives}
successively.

Since $R$ is factorial, every seed coordinate is prime by
Lemma~\ref{lem:cluster-coordinate-primality}. A Weyl group
representative acts by a ring automorphism and thus preserves
primality. A prime cluster monomial consists of a single coordinate
to the first power, which proves the second assertion.
\end{proof}

\section{Theta bases and root filtrations}\label{sec:theta}

Two monomial valuations play different roles. In a seed containing
a frozen coordinate $b$, the least exponent of $b$ tests regularity
along $b=0$. In a seed adapted to a root operator, the greatest
exponent of its active coordinate measures the length of the root
string. We show that neither extremum can cancel in a linear
combination of distinct theta functions.

\subsection{Theta functions and monomial valuations}
Let $\Sigma$ be a seed with extended exchange matrix $B$.
Write $M=\Z^I$ for its lattice of Laurent exponents and
$M^*=\Hom(M,\Z)$ for the dual lattice. We denote the standard basis
of $M$ by $e_j$ and the dual basis by $e_j^*$. For a lattice $L$
and $\mb{F}=\Q$ or $\R$, write $L_{\mb{F}}=L\otimes_{\Z}\mb{F}$.
Each $n\in M^*_{\R}$ defines a \emph{monomial valuation}
\[ v_n\left(\sum_m c_mx^m\right)=\min_{c_m\ne0}\innerprod{m,n}. \]
We take $v_n(0)=+\infty$ and extend to fractions by subtraction.
In another seed the coordinates of the same tropical point are
the values of $v_n$ on the new variables. Indeed, in each exchange
we take the minimum of the values of the two monomials. The initial
forms of the new variables are algebraically independent, since
the exchange of initial forms is birational. Hence the valuation
is again monomial in the new coordinates.

To use \emph{principal coefficients}, transpose the principal
part of $B$ and append the identity matrix below it. In this
column convention the columns of the lower square submatrix
after a sequence of mutations are its \emph{$c$-vectors}.
A \emph{reddening sequence} ends with all
$c$-vectors nonpositive. Its final coefficient matrix is a negative
permutation matrix. By tropical duality the same is true of the
matrix of \emph{$g$-vectors} \cite[Appendix~A]{ShenWeng}.
These are the degrees of the mutable variables for principal
coefficients, with initial mutable degrees the standard basis
and frozen degrees determined by homogeneity.
A seed admitting a reddening sequence is \emph{injective-reachable}.
This property is invariant under mutation \cite[Section~2.2]{Qin}.
A \emph{maximal green sequence} is a reddening sequence in which
each mutation is at a vertex with a nonnegative $c$-vector.

\begin{lemma}\label{lem:word-maximal-green}
The principal exchange matrix of every word seed has a maximal
green sequence. The same holds for its negative.
\end{lemma}

\begin{proof}
Shen--Weng construct a maximal green sequence for the one-sided
string seed of every positive braid
\cite[Theorem~4.1]{ShenWeng}. Its principal matrix is the word
matrix above, up to the global sign determined by the side
carrying the word. Reversing the word sends the closed string
$(k,s(k))$ to $(N+1-s(k),N+1-k)$ and negates the
principal matrix. Apply their theorem to the word and its
reversal.
\end{proof}

In particular, two mixed Laurent charts suffice for the Cox rings
in Theorem~\ref{thm:all-schubert-cox}. The word seed and the last
seed of a reddening sequence have disjoint mutable clusters by the
description of their $g$-vectors. The initial exchange matrix has
full row rank and primitive rows, so
Corollary~\ref{cor:two-mixed-laurent-charts} applies.

For a full-rank seed admitting a reddening sequence, the theta
functions $\vartheta_m$ of Gross, Hacking, Keel, and Kontsevich
form a basis of $\Ui(\Sigma)$ indexed in this chart by $m\in M$,
with $\vartheta_0=1$. Indeed, the reddening sequence places the
negative chamber in the cluster complex
\cite[Lemmas~5.12 and~8.29]{GHKK}. Together with the positive
chamber this gives a large cluster complex. Linear independence
of the exchange rows implies that their nonnegative span is
strictly convex. Hence \cite[Theorem~0.3(7) and Proposition~8.28]{GHKK}
apply. In our row convention the \emph{pointed expansion} is
\begin{equation}\label{eq:theta-pointed-root}
 \vartheta_m=x^m\sum_{a\in\N^{I_{\mathrm{mut}}}}c_{m,a}x^{aB},\qquad c_{m,0}=1.
\end{equation}
The sum is finite. Mutation changes the label $m$ but preserves
the rational function $\vartheta_m$. We will also use the
\emph{frozen translation} identity
$\vartheta_{m+u}=x^u\vartheta_m$ for any $u\in M$ supported on
the frozen coordinates \cite[Equation~(6)]{Tang}.

We use theta reciprocity to express the valuation of $\vartheta_m$
as a function of $m$. Finiteness on the dual side needs a separate
argument, since the vectors defining its walls need not be part
of a lattice basis.

Enumerate the mutable indices first and let $r=|I_{\mathrm{mut}}|$.
In the notation of
Cheung--Magee--Mandel--Muller \cite[Section~4.1]{CMMM}, our seed
datum consists of the maps
\[ P:\Z^r\longrightarrow M,\quad P=B^{\mathsf T},\qquad Q:\Z^r\longrightarrow M^*,\quad Qe_k=e_k^*. \]
Write $C=Q^{\mathsf T}P$, the transpose of the principal part of $B$.
Choose a positive diagonal matrix $D=\op{diag}(d_k)$ with
integer entries for which $D^{-1}C$ is skew-symmetric.
Let $N^\bullet$ be the lattice spanned by $e_k^*/d_k$ for mutable
$k$ and $e_f^*$ for frozen $f$, and let $M^\bullet$ be its dual.
The \emph{chiral dual} has character lattice $N^\bullet$ and maps
$P'=QD^{-1}$ and $Q'=PD$ into $N^\bullet$ and $M^\bullet$,
respectively. The latter map is integral because
$d_j C_{kj}/d_k=-C_{jk}$ and each $d_j$ is integral.

\begin{lemma}\label{lem:finite-dual-theta}
Suppose $B$ has full row rank and its principal part admits a
reddening sequence.
Every theta function of the chiral dual with integral index is a
Laurent polynomial in its positive chart. For each $n\in M^*$,
there is a finite set $A_n\subset M^*$ such that
\[ v_n(\vartheta_m)=\min_{a\in A_n}\innerprod{m,a}\qquad(m\in M). \]
We may take $A_n$ to be the vertex set of the Newton polytope of
the dual theta function $\vartheta^\vee_{n,+}$ in that chart.
\end{lemma}

\begin{proof}
Both $P'$ and $Q'$ are injective. In mutually dual bases for the
two lattices, complete the columns of $Q'$ to a square integral
matrix $A=(Q'\mid K)$ of nonzero determinant. Set
\[ P_0=A^{\mathsf T}P',\qquad Q_0=\begin{pmatrix}I_r\\0\end{pmatrix}. \]
Since $AQ_0=Q'$, the map $A^{\mathsf T}$ is an injective linear
morphism of seed data from $(P',Q')$ to $(P_0,Q_0)$, taking the
positive chamber into the positive chamber. The latter datum
defines an ordinary cluster $\mc{A}$-variety with full-rank
extended matrix and principal matrix
\[ Q_0^{\mathsf T}P_0=(Q')^{\mathsf T}P'=DC^{\mathsf T}D^{-1}=-C. \]
A reddening sequence for $C$ gives one for $-C$ by reversing
the path from the framed to the coframed seed, negating the
matrices and relabeling by the terminal permutation
\cite[Appendix~A, (A.25)]{ShenWeng}. Thus the preceding finiteness
argument applies to $(P_0,Q_0)$ as well.

The monomial substitution $x^u\mapsto x^{A^{\mathsf T}u}$ takes
the dual theta function of index $u$ to the theta function of
index $A^{\mathsf T}u$ for $(P_0,Q_0)$
\cite[Theorem~4.9 and (21)]{CMMM}. Before we set the auxiliary
variables $y$ equal to one, each term of the latter series is a
scalar multiple of $x^{A^{\mathsf T}u+P_0 a}y^a$ for some
$a\in\N^r$. Injectivity of $P_0$ ensures that distinct $a$ give
distinct Laurent exponents. Thus specialization loses no terms.
The specialized series is finite, and $A^{\mathsf T}$ is injective,
so the original dual theta function has finite support.

The same argument for $P$ and $P'$ shows that specialization
preserves both Newton polytopes in the character lattices.
Since $M^*\subseteq N^\bullet$, the covector $n$ is an integral
dual index. We evaluate the dual theta function at the rational
point $m\in(M^\bullet)_{\Q}=M_{\Q}$. Reciprocity
\cite[Corollary~3.2, Claim~4.16 and Theorem~5.19]{CMMM} now gives
\[ v_n(\vartheta_m)=v_m(\vartheta^\vee_{n,+})=\min_{a\in A_n}\innerprod{m,a}, \]
where for now $A_n$ is the vertex set in $N^\bullet$.

We show that these vertices in fact lie in $M^*$. The function
$F(m)=\min_{a\in A_n}\innerprod{m,a}$ is integral on $M$,
since $n$ is integral and $F(m)=v_n(\vartheta_m)$.
For each vertex $a$ the region on which $a$ is the unique
minimizer is a full-dimensional rational open cone. Choose a
lattice point $u$ in it and a basis $m_1,\ldots,m_d$ of $M$.
For every sufficiently large integer $k$, both $ku$ and
$ku+m_j$ remain in this region. Hence
\[ \innerprod{m_j,a}=F(ku+m_j)-F(ku)\in\Z. \]
Thus $a\in M^*$. For a rational covector $n$ we can likewise use
$q^{-1}A_{qn}$ for any positive integer $q$ such that $qn\in M^*$,
since $v_{qn}=qv_n$.
\end{proof}

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:theta-compactification}
Let $R=\Up(\Sigma)$, where the extended
exchange matrix has full rank and its principal part admits a
reddening sequence.
Then there is a rational polyhedral cone $\Xi_\Sigma\subset M_{\R}$
such that
\[ R=\bigoplus_{m\in\Xi_\Sigma\cap M}\C\vartheta_m. \]
We call $\Xi_\Sigma$ the \emph{regular theta cone} and the
corresponding basis the \emph{regular theta basis}. The basis is homogeneous for every
homogeneous seed grading, and its structure constants are nonnegative
integers.

In terms of the sets from Lemma~\ref{lem:finite-dual-theta},
\[ \Xi_\Sigma=\{m\in M_{\R}:\innerprod{m,a}\ge0 \text{ for all }a\in A_{e_f^*},\ f\in I_{\mathrm{fr}}\}. \]
If a homogeneous lattice grading $\gamma:M\to\Gamma$ has a positive
integral coarsening, then
for every $\lambda\in\Gamma$ the slice
$\Xi_\Sigma\cap\gamma^{-1}(\lambda)$ is a bounded rational
polyhedron, possibly empty. Here and below we use the same symbol
for a lattice map and its real linear extension.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:frozen-coordinate-valuations} gives
\[ R=\{g\in\Ui(\Sigma): v_{e_f^*}(g)\ge0\text{ for every }f\in I_{\mathrm{fr}}\}. \]
By \cite[Lemma~4.3]{CMMM}, the cluster scattering functions satisfy
Assumption~3.9 of that paper. Specializing all auxiliary coefficients
to one over $\C$ takes every nonzero integer multiple of a coefficient
monomial to a nonzero scalar. Thus the theta functions are
\emph{valuatively independent} \cite[Theorems~3.8 and~3.10]{CMMM}.
In particular,
\[ v_{e_f^*}\left(\sum_m c_m\vartheta_m\right) =\min_{c_m\ne0}v_{e_f^*}(\vartheta_m). \]
A theta expansion thus belongs to $R$ precisely when each term with
nonzero coefficient belongs to $R$. By Lemma~\ref{lem:finite-dual-theta},
the condition at each frozen variable is a finite system of integral
linear inequalities. Their intersection is the asserted cone.

Let $\gamma:M\to\Gamma$ describe a homogeneous grading. Every exponent
in the seed expansion of $\vartheta_m$ differs from $m$ by an
integral combination of exchange vectors, all of degree zero. Hence
$\deg\vartheta_m=\gamma(m)$. The theta multiplication of
\cite{GHKK} has nonnegative integral structure constants. Because $R$ is a subalgebra, its basis inherits these
structure constants.

Let $h:\Gamma\to\Z$ give the positive coarsening. Nonnegativity on
theta indices and rationality of $\Xi_\Sigma$ give $h\gamma\ge0$
throughout the cone. A nonzero rational cone
$\Xi_\Sigma\cap\ker(h\gamma)$ would contain a nonzero lattice point.
Its theta function and $\vartheta_0=1$ would then be linearly independent
in degree zero, contrary to positivity. Hence $\Xi_\Sigma\cap\ker\gamma$
is also zero. This is the recession cone of every nonempty degree
slice, so each slice is bounded and contains only finitely many lattice
points. Each homogeneous component of $R$ is therefore finite-dimensional.
\end{proof}

\begin{theorem}\label{thm:schubert-theta}
Let $Y$ be a Bott--Samelson variety for any word, or a normal
projective birational contraction preserving its standard affine
chart. Let $\Sigma$ be its minimally lifted word seed. The Cox ring of $Y$ has a
theta basis indexed by the integral points of a rational polyhedral
cone $\Xi_\Sigma$. The basis is homogeneous for the divisor-class
and Cartan-weight gradings.

Let $\gamma:M\to\Cl(Y)$ be the degree map. For every
divisor class $\lambda$, the set
$P_\lambda=\Xi_\Sigma\cap\gamma^{-1}(\lambda)$ is a bounded rational
polyhedron, possibly empty, and
\[ H^0(Y,\OO_Y(\lambda)) =\bigoplus_{m\in P_\lambda\cap M}\C\vartheta_m. \]
The analogous formula for a Cartan-weight space is obtained by adding
the corresponding linear weight equation.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:all-schubert-cox} identifies $\Cox(Y)$ with
$\Up(\Sigma)$. The minor on the successor columns gives full
row rank, and Proposition~\ref{prop:universal-cox-cartan-grading}
gives both gradings. Minimal lifting and contraction preserve the
principal matrix, so Lemma~\ref{lem:word-maximal-green} supplies a
maximal green sequence. The Cox grading has a positive integral
coarsening. Proposition~\ref{prop:theta-compactification} now gives
the basis and the bounded degree slices.
\end{proof}

If $b$ is the active coordinate of a seed adapted to a locally
nilpotent derivation $D$, the valuation at $-e_b^*$ gives the negative
of the $D$-degree. This turns bounds on several root degrees into
inequalities on the same theta index.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:theta-root-filtration}
Assume the hypotheses of Proposition~\ref{prop:theta-compactification}.
Let $D_1,\ldots,D_t$ be locally nilpotent derivations of $R$.
Suppose that, on the fraction field, each $D_j$ has the form
$D_j=L_j\partial_{b_j}$ in some reachable seed, where $b_j$ is a
seed coordinate and $L_j$ is a nonzero scalar multiple of a Laurent
monomial in the other coordinates. Let $n_j$ be the cluster tropical point represented by
$-e_{b_j}^*$ in that seed. Then the same theta basis is compatible
with every intersection of the kernel filtrations, in the sense that
\[ \bigcap_{j=1}^t\ker D_j^{r_j+1} =\bigoplus_{\substack{m\in\Xi_\Sigma\cap M\\ v_{n_j}(\vartheta_m)\ge-r_j\ (1\le j\le t)}} \C\vartheta_m \qquad(r_j\in\N). \]
Each condition on the right is a finite collection of integral linear
inequalities. If the grading has a positive integral coarsening,
the subspace on the left has, in each degree, a basis indexed by
the lattice points of a bounded rational polyhedron.
\end{proposition}

\begin{proof}
Fix $j$ and write $D=D_j$ and $b=b_j$. Let $K$ be the field
generated by the other coordinates of this seed. Then
$R\subset K[b,b^{-1}]$, and $D=L_j\partial_b$ with $L_j\in K^\times$.
In characteristic zero a negative power of $b$ survives every
iterated derivative, and distinct powers cannot cancel. Local
nilpotence therefore gives $R\subset K[b]$. For every nonzero $f\in R$,
\[ \max\{q:D^qf\ne0\}=\deg_b f=-v_{n_j}(f). \]
By valuative independence, the $D$-degree of a finite theta expansion
equals the greatest degree of a term with nonzero coefficient. The
indicated basis elements therefore span $\ker D_j^{r_j+1}$. Since
all these kernels use subsets of the same basis, their intersection
has as basis the intersection of those subsets, even when the
operators do not commute. Lemma~\ref{lem:finite-dual-theta} gives the integral
linear inequalities. Under the grading hypothesis their intersection
with a degree slice lies in the bounded polyhedron of
Proposition~\ref{prop:theta-compactification}.
\end{proof}

By Theorem~\ref{thm:uniform-schubert-root-operators}, this description
applies on every Schubert divisorial section space to all positive
simple-root operators and all stabilizing negative simple-root operators.

\subsection{The regular cone in word coordinates}\label{sec:word-cone}

We give inequalities for the cone of Theorem~\ref{thm:schubert-theta}
in the initial seed. We use the sign convention of
Section~\ref{sec:schubert}, so $B_{k,s(k)}=-1$. Write a theta index
as $m=((m_k)_{k=1}^N,(u_j)_{j\in \mc{S}})$, where $\mc{S}$ indexes the
standard divisors that survive the contraction and $u_j$ is the
coordinate at $\tau_j$. The extended exchange matrix is $\wtd{B}=(B\mid C)$, where
$C_{kj}=\mathbf1_{s(k)=j}-\mathbf1_{k=j}$.
For a Schubert variety in a partial flag variety, take a reduced word
for the minimal coset representative. Then $j\in \mc{S}$ precisely when
deleting $j$ gives a reduced word for a minimal representative of
length $N-1$.

We compute all boundary orders by one sequence of mutations.
At each step let $D$ be the current extended matrix and $m$ the
current label. Mutation at $k$ changes $D$ by matrix mutation
and sends $m$ to the label $m'$ given by
\begin{equation}\label{eq:word-label-transport}
 m'_k=-m_k,\qquad m'_l=m_l+[D_{kl}]_+m_k-D_{kl}\min(m_k,0)\quad(l\ne k).
\end{equation}
This is the tropical mutation rule
\cite[Definition~1.22 and Proposition~3.6]{GHKK},
\cite[Section~2.4]{Qin}.

Start with the lifted word seed and the label $m$ of the theta
function. Visit the positions $j=N,\ldots,1$ in this order.
At position $j$, let $a_1<\cdots<a_d$ be the occurrences of $i_j$
and write $j=a_h$.
\begin{enumerate}
\item If $j\in\mc{S}$, record the current $\tau_j$-coordinate
as $U_j(m)$, where the argument denotes the original label.
\item Whether or not $j\in\mc{S}$, perform the $h-1$ mutations
\begin{equation}\label{eq:word-boundary-sweep}
 a_{d-1},\,a_{d-2},\,\ldots,\,a_{d-h+1}
\end{equation}
in this order, updating the label by \eqref{eq:word-label-transport}
after each mutation. For $h=1$ the list is empty.
\end{enumerate}

\begin{theorem}\label{thm:word-cone}
Let $a_1<\cdots<a_d$ be the occurrences of a letter $i$, and let
$b_i=x_{a_d}$ be its terminal lift. Then
\[ v_{e_{b_i}^*}(\vartheta_m)=\min_{1\le h\le d}\sum_{r=h}^{d} m_{a_r}. \]
For every $j\in \mc{S}$ we have $v_{e_{\tau_j}^*}(\vartheta_m)=U_j(m)$.
Thus $\Xi_\Sigma$ is cut out by the nonnegativity of all the
suffix sums and of the functions $U_j$.
The sequence computes all $U_j(m)$ using
$\sum_i\binom{d_i}{2}$ mutations, where $d_i$ is the number
of occurrences of $i$. The distinct linear forms attained by each
frozen order on full-dimensional regions give precisely the primitive
facet inequalities of $\Xi_\Sigma$.
\end{theorem}

\begin{proof}
Let $D$ be the exchange matrix of a seed in which the column of a frozen
variable $f$ is nonnegative, and let $m'$ be the theta index in this
seed. The pointed expansion of $\vartheta_m$ contains $x^{m'}$ with
coefficient one. Every exponent has the form $m'+nD$ with $n\ge0$.
The least $f$-exponent is therefore $m'_f$, which computes the
valuation of Lemma~\ref{lem:frozen-coordinate-valuations} in any seed.

For $f=b_i$, Proposition~\ref{prop:direct-positive-operators}
gives a nonnegative column after mutations at $a_1,\ldots,a_{d-1}$.
The submatrix on the $i$-positions is a path with successive entries
$B_{a_r,a_{r+1}}=-1$. Within the remaining path, the vertex about to
be mutated meets only its successor. Its mutation thus leaves the
subpath on the later positions unchanged. Let $t_r$ be the coordinate
at $a_r$ just before its mutation for $r<d$, and let $t_d$ be the
final terminal coordinate. Then \eqref{eq:word-label-transport} gives
\[ t_1=m_{a_1},\qquad t_{r+1}=m_{a_{r+1}}+\min(0,t_r). \]
Induction gives the asserted minimum, including the case $d=1$.
On the cell seed these suffix inequalities also follow from Qin's
description of the dominant degrees \cite[Lemma~8.11]{QinIntervals}.

For the boundary sections, consider the auxiliary word obtained by
reversing $\mathbf i$ and using the transposed Cartan matrix.
Write $j^*=N+1-j$. A mutable position $k$ represents the interval
$(k,s(k))$, whose reflection starts at $\rho(k)=s(k)^*$.
Under this identification the auxiliary principal matrix
is $H=B_{\mathrm{prin}}^{\mathsf T}$. Reversing the word changes the
direction of each arrow between adjacent intervals of one letter.
For crossing intervals of distinct letters it interchanges the two
crossing orders. For $k<l<s(k)<s(l)$, the entry $B_{kl}$ equals
$-a_{i_l i_k}$, while $B_{lk}=a_{i_k i_l}$. Transposing the Cartan
matrix interchanges the two magnitudes.
Nested and disjoint intervals of distinct letters contribute zero.
This verifies the identity entry by entry. Matrix mutation preserves
transposition.

Fix $j\in \mc{S}$. The column of $\tau_j$ on the mutable rows is initially
$c=e_{p(j)}-e_j$, with absent or frozen indices omitted. Under $\rho$
this becomes $e_{j^*}-e_{p_{\mathrm{rev}}(j^*)}$ on the mutable indices,
where $p_{\mathrm{rev}}$ denotes the predecessor in the reversed word.
This difference is the mutable
part of the initial degree of Qin's singleton interval variable
$W_{[j^*,j^*]}$ for the auxiliary word
\cite[Definition~8.3 and Lemma~8.4]{QinIntervals}.
Qin uses mutable columns. Transposing our auxiliary row matrix gives
his matrix, with the signs and Cartan entries of
\cite[Equation~(6.1)]{QinIntervals}.

To see that the identification persists under mutation, write the
update for a frozen column at $k$ in the original row convention as
\[ c'_k=-c_k,\qquad c'_l=c_l+[D_{lk}]_+[c_k]_+-[-D_{lk}]_+[-c_k]_+ \quad(l\ne k). \]
This is \eqref{eq:word-label-transport} for the mutable coordinates
in the transposed principal matrix. Thus the column evolves as
the mutable degree of the singleton until that singleton becomes
a seed variable. In Qin's construction we read the reversed word
from the left. At the $v$-th occurrence of a letter of multiplicity
$d$, we mutate at its first $d-v$ occurrences in increasing order.
Just before we process position $j^*$, the variable $W_{[j^*,j^*]}$
occupies the first position of its letter
\cite[Sections~8.1--8.2]{QinIntervals}. Its mutable degree
there is a positive unit vector if the letter is repeated, and
zero otherwise. The $v$-th reversed occurrence is the $h$-th original
occurrence, with $v=d+1-h$. Translating back by $\rho$ therefore gives
\eqref{eq:word-boundary-sweep}. When we record the coordinate
of $\tau_j$, its column is nonnegative. Deleting the other contracted
columns preserves this computation. The frozen-valuation criterion in
Proposition~\ref{prop:theta-compactification} gives the cone. A letter
occurring $d$ times contributes $0+1+\cdots+(d-1)$ mutations.

To identify the facets, write $z$ for the mutable coordinates of
$m$ and $m_f$ for its initial coordinate at a frozen variable $f$. Each update
in \eqref{eq:word-label-transport} adds to the $f$-coordinate a
function of the current mutable coordinates alone. Thus the computed
order has the form $m_f+\xi_f(z)$. Lemma~\ref{lem:finite-dual-theta}
and homogeneity give concavity of $\xi_f$ on rational points, and
continuity extends it to real points. Subdivide the space of mutable
indices according to the signs of the coordinates at successive
mutations. On each full-dimensional region $\xi_f$ agrees with an
integral linear form $L$. Concavity gives $L\ge\xi_f$ everywhere.
Since the full-dimensional regions cover a dense set, their distinct
linear forms have minimum $\xi_f$ on the whole space.

Each inequality $m_f+L(z)\ge0$ defines a facet. Choose $z$ in
an open region attaining $L$, away from the equality hyperplanes
of the other distinct forms for $f$. Set $m_f=-L(z)$ and choose all
other frozen coordinates sufficiently large. The chosen inequality
is then the only equality, and increasing $m_f$ makes every inequality
strict. Its normal is primitive because the coefficient of $m_f$ is
one. For a terminal minor, consecutive suffix sums differ by
independent mutable coordinates. Hence every suffix sum attains the
minimum on an open region and gives a facet.
\end{proof}

\Needspace{12\baselineskip}
\begin{example}\label{ex:word-cone-mixed}
In type $A_4$ take the reduced word $2\,1\,2\,3\,2\,4\,3$.
Its permutation in one-line notation is $34521$. Deleting the third
position gives $34512$, so $\tau_3$ survives on the full-flag
Schubert variety. With the mutable positions ordered as $1,3,4$,
the principal matrix and the column of $\tau_3$ are
\[ \begin{pmatrix}0&-1&0\\1&0&1\\0&-1&0\end{pmatrix}, \qquad (1,-1,0)^{\mathsf T}. \]
For this single divisor there is a shorter calculation. Mutations
at $3$ and $4$ send its column first to $(0,1,-1)^{\mathsf T}$
and then to $(0,0,1)^{\mathsf T}$. The resulting coordinate is
\[ u_3+\min(0,m_3)+\min\bigl(0,m_4+\max(m_3,0)\bigr) =u_3+\min(0,m_3,m_3+m_4). \]
The facet $u_3+m_3+m_4\ge0$ involves two different letters.
\end{example}

\subsection{Theta functions and root strings}

To compute a root derivative modulo lower steps of the kernel
filtration, we need the terms of highest degree in the active
coordinate. In the pointed expansion \eqref{eq:theta-pointed-root},
the pointed monomial has this degree when the active column is
nonpositive. Tang's result allows us to choose this sign without
changing the basis.

\begin{proposition}[Tang]\label{prop:theta-opposite}
Let $\Sigma=(\mathbf x,B)$ be a full-rank injective-reachable seed.
Write $\Sigma^{\mathrm{op}}$ for the seed with the same coordinates
and exchange matrix $-B$. The two seeds define the same theta functions in their common
rational function field. If a subset of the
theta functions is a basis of a subalgebra $R$, it consists of all
theta functions in $R$ for either choice of sign.
\end{proposition}

\begin{proof}
The first assertion is \cite[Proposition~4.2]{Tang}, which includes
the frozen coordinates. The second follows from linear independence
in the common field \cite[Lemma~4.3]{Tang}.
\end{proof}

For a subalgebra $R$ we call a basis consisting of theta functions
a \emph{regular theta basis}. We use the following consequence of
Tang's monomial derivation formula, keeping track of the scalar
for the two directions of a root string.

\begin{proposition}\label{prop:theta-monomial-derivation}
Let $\Sigma=(\mathbf x,B)$ be a full-rank injective-reachable seed.
Suppose a complex subalgebra $R\subseteq\C(\mathbf x)$ has a regular
theta basis $\cB$. Let $D=cx^v\partial_b$ restrict to a locally
nilpotent derivation of $R$, where $c\in\C^\times$, $b$ is frozen,
and $v\in\Z^I$ satisfies $v_b=0$. Assume that all nonzero entries
in the $b$-column of $B$ have the same sign and that
$v_k=0$ for each mutable $k$ with $B_{kb}=0$.

Choose the sign of $B$ so that $B_{kb}\leq0$ for all mutable $k$, and
write $\cB=\{\vartheta_g:g\in S\}$ in this orientation. For every
$g\in S$, the integer $d=g_b$ is nonnegative and is the largest integer
such that $D^d\vartheta_g\ne0$. If $d>0$, then
$g+v-e_b\in S$ and
\begin{equation}\label{eq:theta-leading-derivative}
 D\vartheta_g-cd\,\vartheta_{g+v-e_b}\in\ker D^{d-1}.
\end{equation}
In particular, for every $g\in S$,
\begin{equation}\label{eq:theta-maximal-derivative}
 \frac{D^d\vartheta_g}{d!} =c^d\vartheta_{g+d(v-e_b)}.
\end{equation}
For $r\geq0$, the kernel of $D^r$ on $R$ has basis
$\{\vartheta_g:g\in S,\ g_b<r\}$. The assignment
$\vartheta_g\mapsto\vartheta_{g+v-e_b}$, defined when $g_b>0$, is injective.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:theta-opposite} we may use the indicated
orientation. Full rank and injective reachability give Laurent
finiteness for all theta functions. Apply
\cite[Proposition~3.2]{Tang} to $c^{-1}D=x^v\partial_b$ with
$J=\{k:B_{kb}<0\}$. The support condition on $v$ says exactly that
all mutable factors of $x^v$ lie in $J$. Tang's formula gives
$d=g_b$, compatibility with the kernels of all powers, and
\eqref{eq:theta-leading-derivative} after multiplication by $c$.

The translation $g\mapsto g+v-e_b$ is injective and lowers the
$b$-coordinate by one. Applying $D^{d-1}$ to
\eqref{eq:theta-leading-derivative} kills the remainder and gives
\[ D^d\vartheta_g=cd\,D^{d-1}\vartheta_{g+v-e_b}. \]
Induction on $d$, starting with $d=0$, proves
\eqref{eq:theta-maximal-derivative}.
\end{proof}

\begin{corollary}\label{cor:schubert-theta-root-strings}
Let $Y$ be as in Theorem~\ref{thm:all-schubert-cox}.
For each nonzero positive simple-root operator on $\Cox(Y)$,
the adapted seed of Proposition~\ref{prop:direct-positive-operators}
gives the leading derivative \eqref{eq:theta-leading-derivative}
and the maximal divided derivative \eqref{eq:theta-maximal-derivative}.
For a Schubert variety the same formulas hold for each nonzero
stabilizing negative simple-root operator, in the seed of
Theorem~\ref{thm:uniform-schubert-root-operators}. In particular,
the maximal divided derivative of a theta function is a nonzero
scalar multiple of a theta function.

For any finite family of these derivations $D_a$ and nonnegative
integers $r_a$, the intersection $\bigcap_a\ker D_a^{r_a}$ is spanned by
the theta functions that it contains.
\end{corollary}

\begin{proof}
Each adapted seed has full rank and is injective-reachable. Its active
column has one sign. The support of that column consists precisely of
the mutable positions in the coefficient of the derivation. Hence
Proposition~\ref{prop:theta-monomial-derivation} applies in each chart.
Its description of each kernel gives a common basis for their intersection.
\end{proof}

\subsection{Perfect bases and Levi crystals}

Write $\varepsilon_D(v)=\deg_D v$ for a nonzero vector $v$ in a
module on which $D$ acts locally nilpotently. A basis is
\emph{compatible} with a filtration if each step is spanned by
the basis vectors it contains. The leading formula for the positive operators already determines
the lowering arrows. We prove this one root at a time by passing to
the isotypic components of a finite-dimensional
$\mf{sl}_2$-module.

\begin{lemma}\label{lem:one-sided-perfectness}
Let $V$ be a finite-dimensional $\mf{sl}_2$-module, with
operators $E,F,H$, and let $\cB$ be a weight basis
compatible with the kernels of all powers of $E$. Suppose that
$c\in\C^\times$ and an injective partial map
$\wtd{e}:\cB\dashrightarrow\cB$, defined
exactly on $\{b\in\cB:Eb\ne0\}$, satisfy
\[ Eb-c\varepsilon_E(b)\wtd{e}(b)\in\ker E^{\varepsilon_E(b)-1} \]
for every $b$ with $Eb\ne0$.
Then $\cB$ is also compatible with the kernels of all
powers of $F$. The inverse partial map
$\wtd{f}=\wtd{e}^{-1}$ is defined precisely when
$Fb\ne0$, and
\[ Fb-c^{-1}\varepsilon_F(b)\wtd{f}(b)\in\ker F^{\varepsilon_F(b)-1}. \]
For a basis vector of weight $\mu$, we have
$\varepsilon_F(b)=\varepsilon_E(b)+\mu$.
\end{lemma}

\begin{proof}
Let $V_{\le n}$ be the sum of the isotypic components with highest
weight at most $n$. For a nonzero weight vector $v$ of weight
$\mu$, choose $n$ minimal with $v\in V_{\le n}$. The projection of
$v$ to the isotypic component of highest weight $n$ is nonzero.
The lengths of its two strings give
\[ p=\varepsilon_E(v)=(n-\mu)/2,\qquad q=\varepsilon_F(v)=(n+\mu)/2=p+\mu. \]
Indeed, the projections to the smaller components have shorter
strings in both directions. Thus on each weight space the two
kernel filtrations are reindexings of the filtration by $V_{\le n}$.
The weight basis $\cB$ is compatible with both and induces a basis
in each quotient $W_n=V_{\le n}/V_{\le n-1}$. We denote images
in $W_n$ by bars.

Fix $b\in\cB$ with parameters $n,\mu,p,q$ as above. If $p>0$,
applying $E^{p-1}$ to the leading relation gives
$E^p b=cp\,E^{p-1}\wtd{e}(b)\ne0$. The two sides have the same
weight and both are killed by $E$. Thus $\wtd{e}(b)$ has
weight $\mu+2$ and $E$-degree $p-1$, so its largest highest weight
is again $n$. The remainder has weight $\mu+2$ and $E$-degree
at most $p-2$ if nonzero, so it lies in $V_{\le n-2}$ and disappears
in $W_n$.

For $q>0$, the map $E:(W_n)_{\mu-2}\to(W_n)_\mu$ is an isomorphism
because $W_n$ is a sum of copies of the module of highest weight $n$. Its
matrix in the induced bases has one nonzero entry in each column, so
there is a unique $b'$ with $\wtd{e}(b')=b$ and
$E\bar b'=c(p+1)\bar b$. On $(W_n)_\mu$, $EF$ acts by $(p+1)q$,
so $F\bar b=c^{-1}q\bar b'$. The difference $Fb-c^{-1}q b'$ has
weight $\mu-2$. If nonzero, its highest weight is at most $n-2$ by
parity, so its $F$-degree is at most $q-2$. This gives the required
remainder and shows that it vanishes for $q=1$. If $q=0$, then $Fb=0$
and $(W_n)_{\mu-2}=0$, so no leading arrow ends at $b$.
\end{proof}

Fix a connected reductive group $L$ of finite type, a maximal
torus $T_L$, a Borel subgroup containing it with unipotent radical
$U_L$, and a pinning. Write $P_L=X^*(T_L)$, and write
$E_i,F_i$ for the simple-root operators. A \emph{perfect basis}
in the sense of \cite[Definition~5.49]{BK} is a weight basis
with an injective partial map $\wtd{e}_D$ for each
$D=E_i,F_i$. This \emph{leading arrow} is defined on the basis
vectors $b$ with $Db\ne0$ and satisfies
\[ Db-a_{D,b}\wtd{e}_D(b)\in\ker D^{\varepsilon_D(b)-1}\qquad(a_{D,b}\in\C^\times). \]
We will normalize the coefficients for both
directions at once. Write $\wtd{e}_D^{\max}(m)$ for the label
obtained by following the leading arrow for $D$ from $m$ as many
times as possible.

\begin{proposition}\label{prop:weight-character-normalization}
Let $Y$ be as in Theorem~\ref{thm:all-schubert-cox}, and
suppose that $L$ acts on $Y$ and on $\Cox(Y)$, preserving Cox degrees.
Assume the regular theta basis is homogeneous for $T_L$. For each
nonzero $E_i$, assume it is compatible with all $\ker E_i^r$ and
has an injective leading arrow with coefficient
$c_i\varepsilon_{E_i}(\vartheta_m)$, where $c_i\in\C^\times$ is
independent of $m$. Set $c_i=1$ if $E_i=0$.
Choose a character $\chi:P_L\to\C^\times$ with $\chi(\alpha_i)=c_i$.
Then the basis
$\widehat\vartheta_m=\chi(\wt\vartheta_m)\vartheta_m$
is perfect for both simple-root directions, with leading
coefficient $\varepsilon_D(\vartheta_m)$ for each
$D=E_i,F_i$. In particular,
\[ \frac{D^{\varepsilon_D(\vartheta_m)}\widehat\vartheta_m}{\varepsilon_D(\vartheta_m)!}=\widehat\vartheta_{\wtd{e}_D^{\max}(m)}. \]
Its structure constants for multiplication agree with those of the original
theta basis. Such a character always exists.
\end{proposition}

\begin{proof}
The simple roots form a basis of the root lattice, so the prescribed
values define a character there. It extends to $P_L$ because
$\C^\times$ is divisible.

Fix $i$. On each finite-dimensional Cox-degree piece,
Lemma~\ref{lem:one-sided-perfectness} gives the lowering arrow
with constant $c_i^{-1}$. If $E_i=0$, the rank-one relations force
$F_i=0$ as well. For a nonzero root operator $D$ of weight
$\beta=\pm\alpha_i$, the leading vector has weight
$\wt\vartheta_m+\beta$ and the leading constant is $\chi(\beta)$.
Thus rescaling changes the coefficient to
\[ \chi(\beta)\varepsilon_D(\vartheta_m)\frac{\chi(\wt\vartheta_m)}{\chi(\wt\vartheta_m+\beta)}=\varepsilon_D(\vartheta_m). \]
Applying $D^{\varepsilon_D(\vartheta_m)-1}$ kills the remainder
when $\varepsilon_D(\vartheta_m)>0$, so induction gives the divided
derivative formula. Every term in a product has the sum of the
weights of the factors. Multiplicativity of $\chi$ therefore
leaves all structure constants unchanged.
\end{proof}

Whenever the regular theta basis is homogeneous for $T_L$, the
weights of the seed coordinates define a homomorphism
$\eta:M\to P_L$. Indeed, the initial coordinates and their first
mutations are cluster monomials, hence weight vectors. Each exchange
binomial is then a weight vector. Its two monomials are linearly
independent, so they have equal weight. Thus $\eta$ vanishes on
every exchange row, and \eqref{eq:theta-pointed-root} gives
$\wt\vartheta_m=\eta(m)$.
For a dominant weight $\mu$ let $V_L(\mu)$ be the simple module
of highest weight $\mu$ and $B_L(\mu)$ its crystal.

\begin{corollary}\label{cor:finite-levi-theta-crystal}
Under the hypotheses of
Proposition~\ref{prop:weight-character-normalization}, the
leading root arrows on the regular theta basis of each section
space $H^0(Y,\OO_Y(\lambda))$ form the normal Kashiwara
crystal of that $L$-module. More precisely, write
$\cB_\lambda=\{\vartheta_m:m\in\Xi_\Sigma\cap M,
\ \gamma(m)=\lambda\}$. If
$H^0(Y,\OO_Y(\lambda))\simeq\bigoplus_\mu
V_L(\mu)^{\oplus m_{\lambda,\mu}}$, then
\[ \cB_\lambda\simeq\bigsqcup_\mu B_L(\mu)^{\sqcup m_{\lambda,\mu}}. \]
The weight of $m$ is $\eta(m)$, and its string lengths are
$\varepsilon_i(\vartheta_m)=\deg_{E_i}\vartheta_m$ and
$\varphi_i(\vartheta_m)=\deg_{F_i}\vartheta_m$.
The highest vertices are precisely the theta functions in the
common kernel of the $E_i$. Their multiplicities are given
by Corollary~\ref{cor:levi-branching-cone}.
The arrows are unchanged by the weight-character rescaling and
are independent of the adapted seed used to calculate them.
\end{corollary}

\begin{proof}
The preceding proposition gives a perfect basis in the sense of
Berenstein--Kazhdan \cite[Definition~5.49]{BK}.
Lemma~\ref{lem:one-sided-perfectness} identifies the two
arrows on each rank-one string and gives
$\varphi_i-\varepsilon_i=\innerprod{\eta(m),\alpha_i^\vee}$.
By the perfect-basis theorem \cite[Lemma~5.51 and Theorem~5.55]{BK},
any two perfect bases of this module give isomorphic crystals.
In an irreducible decomposition, the union of the global crystal bases specialized at $q=1$
gives the stated disjoint union \cite[Lemma~5.50]{BK}. Compatibility
with the kernel filtrations identifies the highest vertices with a
basis of $H^0(Y,\OO_Y(\lambda))^{U_L}$. Its weight-$\mu$ subspace
is the multiplicity space of $V_L(\mu)$. In each leading-arrow
relation, the class modulo the smaller kernel determines the leading basis vector
uniquely, hence independently of the chart.
\end{proof}

For the applications, let $L$ be a standard Levi subgroup of finite
type with the induced pinning. Suppose the $L\cap B^+$-action on
$Y$ extends to $L$ and that this action lifts to the graded Cox
ring. We explain why Corollary~\ref{cor:finite-levi-theta-crystal}
then applies. On a fixed divisorial sheaf any two linearizations
of the same group action differ by a character. Indeed, on the
smooth locus their ratio for each group element is an invertible
regular function, hence constant by normality and projectivity.
The cocycle identity makes these constants a character.
Thus changing the torus linearization shifts all weights in a
given Cox degree by the same character. The theta functions remain
weight vectors by Theorem~\ref{thm:schubert-theta}. On a positive
root subgroup there is no nontrivial character, so the operators
agree with those of Corollary~\ref{cor:schubert-theta-root-strings}.
This supplies both kernel compatibility and the required leading
coefficients.

\subsection{Crystal arrows in word coordinates}

In this subsection $B$ denotes the full extended matrix
$\wtd{B}=(B_{\mathbf i}\mid C)$ of Theorem~\ref{thm:word-cone},
including the surviving boundary columns. For $m\in M$, write
$\vartheta_m^B$ for its theta function and
$\sigma_\Sigma(m)$ for the label of this function in
$\Sigma^{\mathrm{op}}$. By Proposition~\ref{prop:theta-opposite}, the
change of labels restricts to a bijection
$\sigma_\Sigma:\Xi_\Sigma\cap M\to\Xi_{\Sigma^{\mathrm{op}}}\cap M$.
To compute it, write $p_k$ for the exchange rows of $B$ and choose $n\in M^*$
so that $n$ and every $n+e_j^*$
are strictly negative on every $p_k$. Such a choice exists by full
row rank, after scaling a rational functional. Then
\begin{equation}\label{eq:theta-opposite-label}
  \sigma_\Sigma(m)_j
  =v_{n+e_j^*}(\vartheta_m^B)-v_n(\vartheta_m^B).
\end{equation}
Indeed, if $h=\sigma_\Sigma(m)$, the pointed expansion for $-B$
contains $x^h$, and every other exponent has the form
$h-\sum_k a_kp_k$ with $a_k\ge0$ and some $a_k>0$.
Both valuations therefore attain their minimum at $h$.
Lemma~\ref{lem:finite-dual-theta} expresses each valuation in
\eqref{eq:theta-opposite-label} as a minimum of finitely many
integral linear forms in $m$. Thus $\sigma_\Sigma$ is integral
piecewise-linear. Interchanging the orientations gives its inverse.

\begin{corollary}\label{cor:tropical-levi-arrows}
Let $Y$ be as in Theorem~\ref{thm:all-schubert-cox} and $L$ a
standard Levi subgroup of finite type. Suppose the given action
of $L\cap B^+$ on $Y$ extends to $L$ and lifts to the graded
Cox ring. For each nonzero $E_i$,
choose the adapted seed $\Sigma_i$ of
Proposition~\ref{prop:direct-positive-operators}, with
$E_i=c_ix^{v_i}\partial_{b_i}$, and set $\zeta_i=v_i-e_{b_i}$.
Let $T_i^-$ be tropical transport from $\Sigma^{\mathrm{op}}$ to
$\Sigma_i^{\mathrm{op}}$ along the adapting mutation sequence, and
write $S_i=T_i^-\circ\sigma_\Sigma$. For $m\in\Xi_\Sigma\cap M$ the
string lengths are
\[ \varepsilon_i(m)=S_i(m)_{b_i},\qquad \varphi_i(m)=\varepsilon_i(m)+\innerprod{\eta(m),\alpha_i^\vee}. \]
On the respective domains $\varepsilon_i(m)>0$ and $\varphi_i(m)>0$,
the arrows in the original word coordinates are
\[ \wtd{e}_i(m)=S_i^{-1}\bigl(S_i(m)+\zeta_i\bigr),\qquad \wtd{f}_i(m)=S_i^{-1}\bigl(S_i(m)-\zeta_i\bigr). \]
For the $r$th iterate replace $\zeta_i$ by $r\zeta_i$ whenever the
corresponding string has length at least $r$. For fixed $r$ these
maps are integral piecewise-affine, preserve the divisor-class
slices, and are independent of the chosen adapted chart.
\end{corollary}

\begin{proof}
Tropical transport is an integral piecewise-linear bijection
\cite[Section~3]{GHKK}, \cite[Section~2.4]{Qin}. Compute $T_i^-$ by
\eqref{eq:word-label-transport} with the opposite exchange matrix at
each step. In $\Sigma_i^{\mathrm{op}}$ the active column is nonpositive.
Proposition~\ref{prop:theta-monomial-derivation} therefore gives the
$E_i$-degree as the $b_i$-coordinate and the raising arrow as
translation by $\zeta_i$. Pulling this translation back by $S_i$ gives
the raising arrow in the word coordinates. By
Lemma~\ref{lem:one-sided-perfectness} its inverse gives the lowering
arrow, with the stated domain and string length. Thus both formulas
compute the intrinsic arrows on each section space.
\end{proof}

\subsection{Horospherical varieties}

A normal $G$-variety with open orbit $G/H$ is \emph{horospherical}
if $H$ contains a maximal unipotent subgroup. A \emph{color} is a
Borel-stable prime divisor in $G/H$. We also call its closure in the
variety a color. The projection $G/H\to G/N_G(H)$ identifies the
colors by inverse image \cite[Section~4.3]{BrionWonderful}.

\begin{corollary}\label{cor:horospherical-adapted-operators}
Let $G$ be a semisimple simply connected complex group, and
let $X$ be a normal projective horospherical $G$-variety
with free divisor class group. Write $G/H$ for its open orbit,
$P=N_G(H)$, taken standard after conjugation, and
$D_1,\ldots,D_s$ for its $G$-stable prime divisors. Start with
the lifted word seed of Theorem~\ref{thm:all-schubert-cox} for
$G/P$. Adjoin $s$ isolated polynomial frozen variables of degrees
$[D_1],\ldots,[D_s]$ and send each color class of $G/P$ to the
class of the corresponding color of $X$.
The resulting graded upper cluster algebra is $\Cox(X)$.
Every nonzero geometric simple-root operator $E_i$ or $F_i$
has an adapted seed obtained by the same mutation sequence as for
$G/P$, with the same monomial coefficient.
\end{corollary}

\begin{proof}
The Cox-ring description of Brion and Gagliardi gives an isomorphism
of graded $G$-algebras
\[ \Cox(X)\simeq\Cox(G/P)[z_1,\ldots,z_s], \]
where $z_j$ is the $G$-invariant canonical section of $D_j$ and the
degrees are as stated
\cite[Theorem~4.3.2 and Lemma~4.1.2]{BrionWonderful}
\cite[Theorems~3.6 and~3.8]{GagliardiCox}. For the semisimple simply
connected group $G$, the equivariant and ordinary divisor class groups
agree by \cite[(4.1.1)]{BrionWonderful}. Thus the isomorphism
respects the lift of the geometric action. Theorem~\ref{thm:all-schubert-cox} identifies the flag factor
with the upper cluster algebra of its lifted seed.
Comparing the coefficients of each $z$-monomial shows that adjoining
the isolated polynomial frozen variables commutes with the intersection
of cluster charts. Every root operator kills the $z_j$, so the seeds of
Theorem~\ref{thm:uniform-schubert-root-operators} remain adapted.
\end{proof}

Since isolated frozen variables contribute no scattering walls, the
regular theta cone is $\Xi_{G/P}\times\R_{\ge0}^s$. The corresponding
basis is $\{\vartheta_m z^a:a\in\N^s\}$, where $\vartheta_m$ runs
through the regular theta basis of $\Cox(G/P)$.
If $\iota:\Pic(G/P)\to\Cl(X)$ sends flag color classes
to their counterparts on $X$, the Cox degree of the basis element indexed by $(m,a)$ is
\[ \gamma_X(m,a)=\iota(\gamma_{G/P}(m)) +\sum_{j=1}^s a_j[D_j]. \]
Slicing by $\gamma_X(m,a)=\lambda$ gives the theta basis of
$H^0(X,\OO_X(\lambda))$. Root operators preserve the flag
degree and $a$, so the crystal is the disjoint union of the
flag crystals occurring in this slice. Only finitely many occur,
because the section space is finite-dimensional.

For a general spherical variety, Brion's description uses a monomial
base change of the invariant boundary parameters
\cite[Theorem~4.3.2]{BrionWonderful}. Such a substitution can introduce
common boundary factors in the exchange relations. Extending the
horospherical argument to this setting therefore requires control of
those factors.

\section{Root invariants and polyhedral applications}\label{sec:polyhedral-applications}

We use the simultaneous kernel filtrations to construct toric
degenerations of two algebras, the common kernel of a family of
derivations and the Rees algebra of their joint filtration. In each
case the theta functions indexed by a Hilbert basis of a cone give
a finite \emph{Khovanskii basis}. This means that their initial
forms generate the associated graded algebra \cite{KavehManon}.

\subsection{Common kernels and Rees algebras}
Let $R=\Up(\Sigma)$, where the extended exchange matrix has full
row rank and its principal part admits a reddening sequence.
Suppose the seed grading $\gamma:M\to\Gamma$ has a positive integral
coarsening $h\circ\gamma$. Let $\mathbf D=(D_1,\ldots,D_t)$ be a
family of nonzero homogeneous locally nilpotent derivations of $R$.
For each $D_j$, choose an adapted seed in the mutation class of
$\Sigma$ and denote its active frozen coordinate by $b_j$.
Write $d_j(f)=\deg_{D_j}f$ for $f\ne0$, $d_j(0)=-\infty$ and
$\mathbf d=(d_1,\ldots,d_t)$.

For $\mathbf r\in\N^t$, the subspace
$F_{\mathbf r}R=\bigcap_{j=1}^t\ker D_j^{r_j+1}$ consists of the
elements satisfying $d_j(f)\le r_j$ for all $j$. Additivity of each
$d_j$ on products makes this a multiplicative filtration. We study
its degree-zero subalgebra $R^{\mathbf D}=F_{\mathbf0}R$ and its
\emph{Rees algebra}
\[ \mathscr R_{\mathbf d}(R)=\bigoplus_{\mathbf r\in\N^t}F_{\mathbf r}R\,\mathbf t^{\mathbf r}\ \subseteq\ R[t_1,\ldots,t_t], \]
where $\mathbf t^{\mathbf r}=\prod_j t_j^{r_j}$ in independent
indeterminates $t_1,\ldots,t_t$. Let $n_j$ be the tropical point
with coordinates $-e_{b_j}^*$ in the seed adapted to $D_j$.
By Lemma~\ref{lem:finite-dual-theta} the function
$\phi_j(m)=v_{n_j}(\vartheta_m)$ extends to $M_{\R}$ as a minimum
of finitely many integral linear forms.

\begin{theorem}\label{thm:root-invariants-degeneration}
The cones
\[
\begin{aligned}
C_{\mathbf d}&=\{m\in\Xi_\Sigma:\phi_j(m)\ge0\text{ for all }j\},\\
\wtd{C}_{\mathbf d}
&=\{(m,\mathbf r)\in\Xi_\Sigma\times\R^t:\phi_j(m)+r_j\ge0\text{ for all }j\}
\end{aligned}
\]
are rational polyhedral. The theta functions indexed by
$C_{\mathbf d}\cap M$ form a basis of $R^{\mathbf D}$. The lattice points
$(m,\mathbf r)$ of $\wtd{C}_{\mathbf d}$ index the basis
elements $\vartheta_m\mathbf t^{\mathbf r}$ of
$\mathscr R_{\mathbf d}(R)$.
Each of $R$, $R^{\mathbf D}$ and $\mathscr R_{\mathbf d}(R)$ is a finitely
generated normal domain and admits a flat graded degeneration
to the normal semigroup algebra of its cone. The basis elements
indexed by the Hilbert basis of the corresponding lattice
semigroup generate the ring. No commutativity assumption on the $D_j$ is needed.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:theta-root-filtration}, the condition
$\vartheta_m\in F_{\mathbf r}R$ is equivalent to
$\phi_j(m)+r_j\ge0$ for every $j$, and the theta functions satisfying
these inequalities span $F_{\mathbf r}R$. Each $\phi_j$ is a minimum
of finitely many integral linear forms, so both cones are rational
polyhedral. On $\Xi_\Sigma\cap M$ we have
$\phi_j(m)=-d_j(\vartheta_m)\le0$. By homogeneity the same bound holds
at rational points and by continuity on all of $\Xi_\Sigma$.
Thus $\mathbf r\ge0$ follows from the defining inequalities.

We construct the three degenerations at once. Let $A$ denote any of
the three algebras, $C$ its cone and $\Lambda$ its lattice, either
$M$ or $M\oplus\Z^t$. Write $S=C\cap\Lambda$ and denote the basis
of $A$ by $(b_m)_{m\in S}$, including the Rees exponents in $m$
when appropriate. Let $p_1,\ldots,p_r$ be the exchange rows,
extended by zeros in the Rees coordinates, and write
$p(q)=\sum_i q_i p_i$ for $q\in\N^r$. These rows are linearly
independent, so $u\preceq v$ if $v-u\in p(\N^r)$ defines a partial
order on $\Lambda$. We claim that
\[ b_mb_n=b_{m+n}+\sum_{q\ne0} c_q b_{m+n+p(q)}, \]
where the sum is finite and ranges only over labels in $S$.
Indeed, in any finite basis expansion, each minimal label contributes
its pointed monomial without cancellation by
\eqref{eq:theta-pointed-root}. Every other Laurent exponent lies
above one of these labels. Thus the minimal labels are exactly the
minimal exponents of the Laurent expansion, with the same
coefficients. Multiplying the two pointed expansions gives the
unique minimal exponent $m+n$ with coefficient one.

Choose an integral linear form $\ell$ on $\Lambda$ with
$\ell(p_i)>0$ for all $i$. Such a form exists by linear
independence of the rows, after clearing denominators.
For an indeterminate $u$ of degree zero, set
\[ B_m=u^{-\ell(m)}b_m,\qquad \mc{A}_\ell=\bigoplus_{m\in S}\C[u]B_m\ \subseteq\ A[u,u^{-1}]. \]
The product formula becomes
\[ B_m B_n=B_{m+n}+\sum_{q\ne0}c_q u^{\ell(p(q))}B_{m+n+p(q)}. \]
Thus $\mc{A}_\ell$ is a graded algebra, free over $\C[u]$.
Inverting $u$ gives $A[u,u^{-1}]$. At $u=0$ every term in the sum
vanishes, so the special fiber is $\C[S]$. This semigroup algebra
is normal because $S=C\cap\Lambda$ is saturated. The decreasing
filtration $\mc{F}^k A=\op{span}_{\C}\{b_m:\ell(m)\ge k\}$
has extended Rees algebra $\mc{A}_\ell$ and associated graded
algebra $\C[S]$.

For finite generation we use the positive grading. By
Proposition~\ref{prop:theta-compactification}, $h\circ\gamma$ is
strictly positive on $\Xi_\Sigma\setminus\{0\}$. For the Rees
algebra we use the degree $h(\gamma(m))+\sum_j r_j$. This is
strictly positive on every nonzero point of $\wtd{C}_{\mathbf d}$
because all $r_j$ are nonnegative. In each of the three cases $C$
is therefore pointed, and its intersection with a fixed degree
hyperplane is bounded. In particular, there are only finitely many
labels in each degree.

By Gordan's lemma $S$ has a finite \emph{Hilbert basis} $H$, its
minimal set of nonzero generators. For $m=h_1+\cdots+h_s$ with
$h_i\in H$, the product $B_{h_1}\cdots B_{h_s}$ has coefficient
one at $B_m$. We take the empty product if $m=0$. All other labels
have the same degree as $m$, since the exchange rows have degree
zero, and strictly larger $\ell$-value. Descending induction on
$\ell$ in each degree shows that the $B_h$, $h\in H$, generate
$\mc{A}_\ell$ over $\C[u]$. Specializing at $u=1$ gives
generators for $A$. Their initial forms generate $\gr_{\mc{F}}A$
because they are the semigroup monomials indexed by $H$.

Finally, $R$ is normal as an intersection of mixed Laurent rings.
In the seed adapted to $D_j$, let $K_j$ be the field generated by
the inactive coordinates. The kernel of $D_j$ on $\Frac R=K_j(b_j)$
is $K_j$ because $D_j$ is a nonzero multiple of $\partial_{b_j}$
over $K_j$. Hence $R^{\mathbf D}=R\cap\bigcap_j K_j$ is normal.
On $R\setminus\{0\}$ the valuation $v_{n_j}$ of $\Frac R$ equals
$-d_j$. Its Gauss extension $\wtd{v}_j$ to $(\Frac R)(\mathbf t)$
satisfies
\[ \wtd{v}_j\Bigl(\sum_{\mathbf r} f_{\mathbf r}\mathbf t^{\mathbf r}\Bigr)=\min_{f_{\mathbf r}\ne0}\bigl(v_{n_j}(f_{\mathbf r})+r_j\bigr). \]
Thus
$\mathscr R_{\mathbf d}(R)=R[t_1,\ldots,t_t]\cap\bigcap_j\OO_{\wtd{v}_j}$,
an intersection of integrally closed domains.
\end{proof}

\subsection{Branching multiplicities}

\begin{corollary}\label{cor:levi-branching-cone}
Let $L$ be a connected reductive group of finite type with maximal
torus $T_L$ and maximal unipotent subgroup $U_L$ as in
Section~\ref{sec:theta}. Suppose $L$ acts on a Cox ring $R$ from Theorem~\ref{thm:all-schubert-cox}, preserving
Cox degrees. Assume that the theta basis is homogeneous for
$T_L$ and that each nonzero positive simple-root operator
admits an adapted seed. Write $\gamma$ for the Cox-degree map and $\eta$
for the weight map. For $\mathbf d=(\deg_{E_i})_{E_i\ne0}$, the ring
$R^{U_L}$ has theta basis indexed by $C_{\mathbf d}\cap M$
and degenerates to $\C[C_{\mathbf d}\cap M]$. The multiplicity
of the simple module of highest weight $\mu$ in
$H^0(Y,\OO_Y(\lambda))$ is
\[ \#\{m\in C_{\mathbf d}\cap M: \gamma(m)=\lambda,\ \eta(m)=\mu\}. \]
\end{corollary}

\begin{proof}
The $U_L$-invariants are the common kernel of the positive
simple-root operators, so Theorem~\ref{thm:root-invariants-degeneration}
gives the basis and degeneration. In any irreducible $L$-module
the $U_L$-invariant line has the highest weight of the module.
By complete reducibility, the dimension of the weight-$\mu$
subspace of $(R^{U_L})_\lambda$ is therefore the desired multiplicity.
\end{proof}

Finite generation of these invariants is classical \cite{Grosshans}.
For the crystals of Corollary~\ref{cor:finite-levi-theta-crystal},
Lemma~\ref{lem:one-sided-perfectness} gives
$\deg_{F_i}\vartheta_m=\deg_{E_i}\vartheta_m+
\innerprod{\eta(m),\alpha_i^\vee}$.
Thus the same inequalities, together with the weight map, also
describe the filtration by the negative simple-root operators.

\subsection{Interior lattice points and adjoint sections}

\begin{proposition}\label{prop:theta-interior-translation}
Under the hypotheses of Theorem~\ref{thm:root-invariants-degeneration},
let $g$ be the theta index of
$b=\prod_{f\in I_{\mathrm{fr}}}x_f$. Then
\[ \interior(\Xi_\Sigma)\cap M=g+(\Xi_\Sigma\cap M),\qquad \interior(\wtd{C}_{\mathbf d})\cap(M\oplus\Z^t) =(g,2,\ldots,2)+(\wtd{C}_{\mathbf d}\cap(M\oplus\Z^t)). \]
Consequently the two normal semigroup algebras are Gorenstein,
with canonical-module generators in degrees $\gamma(g)$ and
$(\gamma(g),2,\ldots,2)$, respectively. For the Cox rings of
Theorem~\ref{thm:all-schubert-cox}, $\gamma(g)=-K_Y$.
\end{proposition}

\begin{proof}
Write $\psi_f(m)=v_{e_f^*}(\vartheta_m)$. Multiplication by the
frozen product gives $\vartheta_{m+g}=b\vartheta_m$. Since $b$
has order one at each frozen coordinate and polynomial degree one in each
active coordinate,
\[ \psi_f(m+g)=\psi_f(m)+1,\qquad \phi_j(m+g)=\phi_j(m)-1 \]
on lattice points. In particular $\psi_f(g)=1$ and $\phi_j(g)=-1$.

By Lemma~\ref{lem:finite-dual-theta}, each defining function
$\psi_f(m)$ or $\phi_j(m)+r_j$ is a minimum of finitely many
integral linear forms. At $g$ and $(g,2,\ldots,2)$, respectively,
all the defining functions of the two cones have value one.
In particular both cones are full-dimensional, and a lattice
point is interior exactly when every defining function has
value at least one. The two shifts above decrease all these
values by one upon subtracting the corresponding vector.
This proves both lattice identities. The Danilov--Stanley
description of the canonical module then gives the stated
generators \cite[Theorem~6.3.5]{BrunsHerzog}. For the Cox rings,
the sum of the frozen degrees is $\gamma(g)=-K_Y$.
\end{proof}

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:adjoint-theta-slices}
Let $Y$ be as in Theorem~\ref{thm:all-schubert-cox}, and write
$P_\lambda=\Xi_\Sigma\cap\gamma^{-1}(\lambda)$.
For every integral class $\lambda$ in the interior of the
effective cone,
\[ \relint(P_\lambda)\cap M=g+(P_{\lambda+K_Y}\cap M),\qquad \#(\relint(P_\lambda)\cap M)=h^0(Y,\OO_Y(\lambda+K_Y)). \]
In particular, $-K_Y$ is interior to the effective cone and
$g$ is the unique relative-interior lattice point of
$P_{-K_Y}$. If $K=\ker\gamma$, the polar of
$P_{-K_Y}-g\subset K_{\R}$ is a lattice polytope in $K^*$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:schubert-theta} identifies the effective classes
with the degrees of lattice points in $\Xi_\Sigma$. By rational
polyhedrality the effective cone is therefore $\gamma(\Xi_\Sigma)$.
For $\lambda$ in its interior and $\epsilon>0$ sufficiently small,
choose $m\in\Xi_\Sigma$ of degree $\lambda-\epsilon\gamma(g)$.
Then $m+\epsilon g$ lies in the fiber over $\lambda$ and satisfies
every facet inequality strictly. Hence
$\relint(P_\lambda)=\interior(\Xi_\Sigma)\cap\gamma^{-1}(\lambda)$.
Restricting Proposition~\ref{prop:theta-interior-translation} to this
fiber gives the translation formula, and
Theorem~\ref{thm:schubert-theta} gives the count.

The surjection $\gamma$ takes the interior point $g$ to $-K_Y$.
The uniqueness assertion follows from $P_0=\{0\}$. If $Y$ is a point,
the slice and its polar are both $\{0\}$. Otherwise let $a_j$ run
through the linear forms defining the minima $\psi_f$. Each satisfies
$a_j(g)=1$, since $\vartheta_{\pm g}=b^{\pm1}$ gives
$\psi_f(g)=1$ and $\psi_f(-g)=-1$. Thus $P_{-K_Y}-g$ is cut out in $K_{\R}$ by
$a_j(v)\ge-1$. Taking the polar with the convention
$P^\circ=\{\xi:\innerprod{\xi,v}\le1\text{ for all }v\in P\}$
gives $(P_{-K_Y}-g)^\circ=\conv\{-a_j|_K\}$, a lattice polytope.
\end{proof}

\section{Examples}

In the two flag varieties below we choose the signs of $E_i$ and
$F_i$ in pairs so that the coefficients of the simple-root operators
in the indicated charts are positive. This choice preserves the
rank-one commutator relations.

\subsection{The full flag variety of \texorpdfstring{$\SL_3$}{SL(3)}}

The flag variety of $\SL_3$ is the incidence variety of lines
and planes in $\C^3$. Take the reduced word $(1,2,1)$ for the
longest element. Only the middle boundary divisor is contracted,
so $\tau_2=1$. Write
\[ x=x_1,\qquad a=\tau_1,\qquad b=x_3,\qquad c=x_2,\qquad d=\tau_3. \]
Take $[b:x':d]$ as homogeneous coordinates of the line and
$[p_{12}:p_{13}:p_{23}]=[c:x:a]$ as Pl\"ucker coordinates of the
plane. The incidence equation $ba-x'x+dc=0$ is precisely the exchange
relation at $x$. Thus
\[ R=\Cox(\SL_3/B^+)=\C[x,x',a,b,c,d]/(xx'-ab-cd). \]
The variables $x,a,c$ have degree $(1,0)$ and $x',b,d$ have degree
$(0,1)$. We use the seed $(x,a,b,c,d)$ with exchange row
$p=(0,1,1,-1,-1)$, opposite to the word orientation. By
Proposition~\ref{prop:theta-opposite} this choice changes the labels
of the theta functions but preserves the functions themselves.

For $m=(q,A,B,C,D)\in\Z^5$, the regular theta cone is
\begin{equation}\label{eq:slthree-theta-cone}
 A\ge0,\quad B\ge0,\quad C\ge0,\quad D\ge0, \quad C+q\ge0,\quad D+q\ge0.
\end{equation}
The corresponding basis element is
\[
\vartheta_m=
 \begin{cases}
 x^q a^A b^B c^C d^D,&q\ge0,\\
 (x')^{-q}a^A b^B c^{C+q}d^{D+q},&q<0.
 \end{cases}
\]
These are precisely the monomials containing at most one of $x,x'$.
They are theta functions because each is a cluster monomial. For
$q<0$ the pointed term of $x'$ is $cd/x$, which accounts for the
shift by $q$ in the two exponents.
The incidence relation reduces every monomial to a sum of these
monomials, and their distinct leading Laurent monomials give
linear independence. The Cox degree is $\gamma(m)=(q+A+C,B+D)$.
For $r,s\ge0$, the degree-$(r,s)$ slice contains
$(r+1)(s+1)(r+s+2)/2$ lattice points, the dimension of the
corresponding irreducible $\SL_3$-module.

Adding a multiple of the second row to the first, or of the third
row to the second, gives the simple-root operators
\[ E_1=a\partial_x+x'\partial_b,\qquad E_2=x\partial_c+d\partial_{x'}. \]
On the initial seed $E_2=x\partial_c$. After mutation at $x$,
$E_1=x'\partial_b$. In the first chart $x'$ has $c$-degree one,
and in the second $x$ has $b$-degree one. Hence
\[ \deg_{E_1}\vartheta_m=B+\max(q,0),\qquad \deg_{E_2}\vartheta_m=C. \]
Setting both degrees to zero gives the face $q=B=C=0$ of the
regular cone. Thus $R^{U^+}=\C[a,d]$, with basis element $a^rd^s$
in each degree $(r,s)$ with $r,s\ge0$.
In degree $(1,1)$, which affords the adjoint representation,
$\ker E_1^2\cap\ker E_2^2$ is spanned by six of the eight standard
monomials. The excluded monomials are $xb$, of $E_1$-degree
two, and $cx'$, of $E_2$-degree two.

The two filtrations also give a hypersurface presentation of their
Rees algebra.
Let $u,v$ record the bounds on the $E_1$- and $E_2$-degrees,
respectively, and set
\[ X=xu,\qquad X'=x'v,\qquad B_1=bu,\qquad C_2=cv. \]
For $\mathbf d=(\deg_{E_1},\deg_{E_2})$ we obtain
\[ \mathscr R_{\mathbf d}(R)=\C[a,d,u,v,X,X',B_1,C_2]/(XX'-aB_1v-dC_2u). \]
Indeed, the relation reduces every monomial to a sum of monomials
not divisible by $XX'$. These map bijectively to the basis elements
$\vartheta_m u^r v^s$ of Theorem~\ref{thm:root-invariants-degeneration}.
The factors $X,X',B_1,C_2$ supply the least possible exponents of
$u,v$ for each standard monomial, and the remaining powers of $u,v$
account for the excess over these bounds.

For the degeneration choose $\ell(m,r,s)=A$, so $\ell(p)=1$.
Since the pointed term of $x'$ is $cd/x$, only $a$ among these
eight generators has nonzero $\ell$-value. In the family of
Theorem~\ref{thm:root-invariants-degeneration} we therefore replace
$a$ by $t^{-1}a$, where $t$ is the deformation parameter. Denoting the lifted
generators by the same letters, we obtain the single relation
\[ XX'=dC_2u+t\,aB_1v. \]
The same monomials form a basis over $\C[t]$, and the binomial at
$t=0$ defines the normal toric fiber.

Compatibility with the kernel filtration can fail for a nonstandard Levi.
Consider the Levi containing the diagonal torus with roots
$\pm(\alpha_1+\alpha_2)$. Its positive operator is
$E=[E_1,E_2]$. It sends $ab$ to $-ad$ and $cd$ to $ad$.
Thus $ab+cd$ belongs to $\ker E$, although neither of its two
theta summands does.

The frozen product $abcd$ is the theta function of index
$g=(0,1,1,1,1)$. Each primitive defining form in
\eqref{eq:slthree-theta-cone} takes value one at $g$, so
translation by $g$ takes regular lattice points to interior
lattice points as in Proposition~\ref{prop:theta-interior-translation}.

\subsection{A singular Schubert variety}\label{subsec:singular-schubert}

Let $Y=X_{3412}^{B^+}\subset\SL_4/B^+$, with reduced word
$\mathbf i=(2,1,3,2)$, and let $F_\bullet$ be the standard flag in
$\C^4$. A flag $L\subset P\subset H$ belongs to $Y$ precisely when
$L\subset F_3$ and $F_1\subset H$. For fixed $(L,H)$ the choice of $P$ amounts to a line in $H/L$.
Thus forgetting $P$ exhibits $Y$ as a $\mb{P}^1$-bundle over
the incidence hypersurface
\[ Q=\{([\ell_1:\ell_2:\ell_3],[h_2:h_3:h_4]): \ell_2h_2+\ell_3h_3=0\}\subset\mb{P}^2\times\mb{P}^2. \]
The singular locus of $Q$ is the point $(F_1,F_3)$, where its local
equation is $uv+zt=0$. The singular locus of $Y$ is the
$\mb{P}^1$ above this point.

The four single-letter deletions of $\mathbf i$ are reduced and
give distinct elements of length three. The standard boundary
divisors of $Z_{\mathbf i}$ therefore map to distinct Schubert
divisors $D_j$ on $Y$. Their classes $e_j=[D_j]$ form a basis of
$\Cl(Y)$.
On the standard affine chart the first two columns of $g_{\le4}$ are
$(z_2,z_1,1,0)^{\mathsf T}$ and $(-z_4,-z_3,0,1)^{\mathsf T}$.
The four prefix minors and the first mutant are
\[ (f_1,f_2,f_3,f_4)=(z_1,z_2,z_3,z_1z_4-z_2z_3),\qquad f_1'=z_4. \]
Let $x,a,b,c$ be the four initial lifts and $y$ the mutation
of the sole mutable coordinate $x$. Then
\[ \Cox(Y)=\C[x,y,a,b,c,\tau_1,\tau_2,\tau_3,\tau_4] /(xy-\tau_4ab-\tau_1c). \]
A Laurent polynomial in the $x$-chart is regular in the $y$-chart
exactly when
its coefficient of $x^{-k}$ is divisible by $(\tau_4ab+\tau_1c)^k$
for every $k>0$. Each divisible term can be written as a
polynomial term in $y$. This gives the same presentation for the
ordinary and upper cluster algebras.

The boundary sections have $\deg\tau_j=e_j$, and the remaining degrees are
\[ \deg x=e_1,\quad \deg a=e_1+e_2,\quad \deg b=e_1+e_3,\quad \deg c=\deg y=e_1+e_2+e_3+e_4. \]
The restrictions of the three fundamental line bundles, of degrees
$\deg a,\deg c,\deg b$ respectively, form a basis of $\Pic(Y)$
\cite[Proposition~2.2.8]{BrionFlags}. Thus
\[ \Pic(Y)=\{d\in\Z^4:d_1-d_2-d_3+d_4=0\},\qquad -K_Y=4e_1+3e_2+3e_3+2e_4, \]
where the anticanonical class is the sum of the frozen degrees.

Choose $B=(0,1,1,-1,-1,0,0,1)$ in the coordinate order
$(x,a,b,c,\tau_1,\ldots,\tau_4)$.
Write $u=(u_1,u_2,u_3,u_4)$ and $\tau^u=\prod_j\tau_j^{u_j}$.
For $m=(p,q,r,s,u)$ the regular theta cone is
\begin{equation}\label{eq:singular-theta-cone}
 q,r,s,u_1,u_2,u_3,u_4\ge0,\qquad p+s\ge0,\qquad p+u_1\ge0.
\end{equation}
If $p\ge0$, the theta function is $x^pa^qb^rc^s\tau^u$.
If $p=-k<0$, it is
$y^ka^qb^rc^{s-k}\tau_1^{u_1-k} \tau_2^{u_2}\tau_3^{u_3}\tau_4^{u_4}$.
As in the preceding example, eliminating $xy$ gives a basis of
cluster monomials. Nonnegativity of their exponents gives
\eqref{eq:singular-theta-cone}. In Theorem~\ref{thm:word-cone},
the two suffix sums at $c$ are $s,p+s$, and the order at
$\tau_1$ is $u_1+\min(0,p)$. This yields the same inequalities.
To obtain the section space of degree
$d$, impose
\[ d_1=p+q+r+s+u_1,\quad d_2=q+s+u_2,\quad d_3=r+s+u_3,\quad d_4=s+u_4. \]

All three positive simple-root operators act nontrivially, but
only the rank-one subgroup $G_2$ preserves $Y$. The two cluster
charts give the following formulas. Here $\varepsilon_D(m)$ denotes
the $D$-degree of $\vartheta_m$.
\[
\renewcommand{\arraystretch}{1.16}
\begin{array}{cccc}
\hline
 D&\text{mutable coordinate}&\text{derivation in this chart}&\varepsilon_D(m)\\ \hline
 E_1&x&x\tau_2\partial_a&q+\max(0,-p)\\
 E_3&x&x\tau_3\partial_b&r+\max(0,-p)\\
 F_2&x&x\partial_{\tau_1}&u_1\\
 E_2&y&y\partial_c&p+s\\ \hline
\end{array}
\]
In each row we differentiate with the other coordinates of that
seed fixed. For instance, the exchange gives $E_2x=\tau_1$ and
$F_2y=c$. If $p<0$, then $y^{-p}$ contributes $-p$ to the
$a$-degree in the $x$-chart, explaining the first correction term.
The last column describes all simultaneous kernel bounds. For example,
$\varepsilon_{E_1}(m)\le r_1$ is equivalent to $q\le r_1$ and
$q-p\le r_1$. Setting all three positive-root degrees to zero
gives the common kernel $\C[\tau_1,\ldots,\tau_4]$.

For the simple root $\alpha_2$ the crystal has coroot weight $u_1-p-s$ and arrows
\[ \wtd{e}_2(m)=m-e_x+e_{\tau_1}\quad(p+s>0),\qquad \wtd{f}_2(m)=m+e_x-e_{\tau_1}\quad(u_1>0). \]
Here $e_x,e_{\tau_1}$ are the unit exponent vectors of $x$ and
$\tau_1$. Both arrows preserve the Cox degree. For instance, take
$D=e_1+e_2+e_3$. Since $1-1-1+0\ne0$, this class is non-Cartier.
The degree equations force $s=u_4=0$, so $p\ge0$ and
$p+q+r+u_1=1$. The four choices give one string and two isolated
vertices,
\[ x\tau_2\tau_3\xrightarrow{\ \wtd{e}_2\ }\tau_1\tau_2\tau_3,\qquad a\tau_3,\qquad b\tau_2. \]
Hence, for this $\SL_2$,
$H^0(Y,\OO_Y(D))\simeq V(1)\oplus 2V(0)$, where $V(n)$ has
highest weight $n$.
The frozen product has theta index $g=(0,1,1,1,1,1,1,1)$, at which each
primitive facet form in \eqref{eq:singular-theta-cone} has value one.
This realizes the interior translation of Proposition~\ref{prop:theta-interior-translation}.

We finish the example by applying
Proposition~\ref{prop:schubert-projection-clusters}. The projection
$(L,P,H)\mapsto P$ is birational onto $\op{Gr}(2,4)$.
For general $P$ its inverse takes $L=P\cap F_3$ and $H=P+F_1$.
Only $D_1$ survives as a divisor, so $\tau_2,\tau_3,\tau_4$
specialize to one. In Pl\"ucker coordinates the resulting tuple
$(x,a,b,c,\tau_1;y)$ is $(p_{24},p_{14},p_{23},p_{12},p_{34};p_{13})$,
and the exchange is $p_{24}p_{13}=p_{14}p_{23}+p_{12}p_{34}$.
Here $w^{-1}\alpha_1=\alpha_3$, so the third case of
Theorem~\ref{thm:uniform-schubert-root-operators} applies. The negative simple-root
subgroup adds a multiple of row one to row two. Its derivation
sends $p_{24},p_{23}$ to $p_{14},p_{13}$, respectively, up to a
common pinning scalar. After mutating $p_{24}$ to $p_{13}$, the only
moving coordinate is the terminal minor $p_{23}$ indexed by $3$,
and $F_1$ is a scalar multiple of $p_{13}\partial_{p_{23}}$.

\subsection{An equivariant compactification of the affine plane}
\label{subsec:equivariant-plane}

Let $Y$ be the blowup of $\mb{P}^2$ at
$[1:0:0]$ and $[0:1:0]$, with homogeneous coordinates $[X_0:X_1:X_2]$.
The toric Cox ring is $R=\C[a,b,c,e,f]$ \cite{ADHL}. Here $a,b,c$
are the canonical sections of the strict transforms of the three
coordinate lines, in order, and $e,f$ correspond to the two
exceptional divisors, respectively. On the invariant affine plane
$C=\{X_2\ne0\}$ the coordinates are
$x=X_0/X_2=a/(ce)$ and $y=X_1/X_2=b/(cf)$.
The action $[X_0:X_1:X_2]\mapsto[X_0:X_1+tX_2:X_2]$ fixes the line at
infinity pointwise, so it lifts through both blowups. Its
infinitesimal action on $C$, after choosing the sign of the
parameter, is $D=\partial_y$.

Give $\C[C]$ the rank-one seed with mutable coordinate
$y$, frozen coordinate $z_0=xy-1$, and exchange
$yx=z_0+1$. In the boundary basis $(c,e,f)$, the expressions
$x=a/(ce)$ and $y=b/(cf)$ give the first two pole vectors below.
Since $xy$ has a pole along each boundary divisor, subtracting one
does not change any of its orders. Thus
\[ \nu(x)=(1,1,0),\qquad \nu(y)=(1,0,1),\qquad \nu(z_0)=(2,1,1). \]
The lifted seed is $(b,z,c,e,f)$, where
$b$ is mutable and $z=ab-c^2ef$ is frozen. Its exchange is
$ba=z+c^2ef$.
The mixed Laurent charts have coordinate rings $R[b^{-1}]$ and
$R[a^{-1}]$. Since $a$ and $b$ are relatively prime in $R$,
these localizations intersect in $R$. Thus the polynomial upper
cluster algebra of the lifted seed equals $\Cox(Y)$.

The lifted action fixes $a,c,e,f$ and satisfies
$\wtd{D} b=cf$ and $\wtd{D} z=acf$.
The moving coordinates $(b,z)$ form an oriented chain. Mutation at $b$
gives the seed $(a,z,c,e,f)$ with
$\wtd{D}=acf\,\partial_z$. This applies
Proposition~\ref{prop:equivariant-adaptation} to an equivariant
compactification beyond the Schubert setting. Indeed, $Y$ has
dimension two and Picard rank three, which exceeds the Picard
rank of a two-dimensional Bott--Samelson variety or any of its
birational contractions.

\section*{Declaration of generative AI and AI-assisted technologies}
During the development of the paper, the author used ChatGPT to
assist in exploring and formulating proof arguments. The author
subsequently checked, revised, and independently verified all
arguments and takes full responsibility for the mathematical
content of the paper.

\clearpage
\bibliographystyle{amsplain}

\end{document}